\documentclass[11pt]{article}
\usepackage[a4paper,margin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,enumitem,mathtools,booktabs,array}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\Om}{\Omega}
\title{Weak Hilbert embeddings of orthomodular posets:\\finite moments, effect extensions and Boolean gluing}
\author{Joaquim Reizi Higuchi\\
\small Graduate School, Program in Natural Sciences, The Open University of Japan\\
\small \href{https://orcid.org/0009-0006-1392-3770}{ORCID: 0009-0006-1392-3770}}
\date{24 December 2026 \quad (consolidated version 0.9)}
\begin{document}
\maketitle
\begin{abstract}
We develop complementary partial results on Harding--Wang Problem 8, distinguishing injective weak Hilbert embeddings, noninjective projection models, effect-valued states and order-reflecting models. For a fixed finite orthomodular poset an all-orders moment test with a uniform positive label gap is exact. No one order suffices across all finite sources, even with a scalar projection model and separation at least $5/24$. A separate rank-three family simultaneously defeats bounded moment and local Boolean tests with separation at least $5/72$. Operator-valued effect extensions and signed-state extensions are treated under explicit graph hypotheses; a two-terminal bipartite replacement preserves extendibility of prescribed exterior projections. For faithful local models, Boolean seams and finite noncommutative matrix interfaces admit exact criteria under stated hypotheses. We strengthen the operator-algebraic part by a path theorem for nonzero unital complex vertex $C^*$-algebras on a finite tree with specified unital injective edge maps: successive least dominating projections in edge biduals determine all forced projection orders. A simple cycle instead requires equality of exact endpoint transports along both arcs. The resulting criteria concern specified local models, not the existence of freely chosen models for arbitrary posets. The general Problem 8 remains open in this work.
\end{abstract}
\tableofcontents
\section{Introduction: what the partial solutions determine}
Harding and Wang ask for the conditions under which an orthomodular poset embeds into the projection lattice of some Hilbert space \cite[Problem~8, Section~5]{HW}. Their distinction between noninjective projection models and embeddings is fundamental. A model of every orthogonal partition is not necessarily an injective map on source elements, and source order preservation does not imply order reflection. A strong lattice embedding imposes still more equations, as in Problem~7; Problem~9 instead broadens the target to arbitrary OMLs. Here the embedding problem is understood in the weak, injective, finitary sense, with explicit additional hypotheses whenever order reflection or preservation of a prescribed concrete operator algebra is required.
\smallskip

The present version reorganizes the results of \cite{v02,v05,v06,v07,v08} into a hierarchy of four different questions. Finite-dimensional classical models, abstract moment functionals and concrete operators are not interchangeable. Effect states take values in the partial algebra of positive contractions with sum defined whenever the sum is again at most the unit, following Foulis and Bennett's effect-algebra framework \cite{foulisbennett}. The partial addition is preserved by a projection model, but positive contractions need not be projections.

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.27\textwidth}>{\raggedright\arraybackslash}p{.33\textwidth}>{\raggedright\arraybackslash}p{.31\textwidth}@{}}
\toprule
Question & Exact positive result & Limitation\\ \midrule
Fixed finite source & All-order separated moments reconstruct one faithful projection model & A common bounded order across all finite sources fails\\
Graph-partition sources & Matching, signed-state and effect conditions in stated graph classes & Local agreement does not imply global projection embeddability\\
Boolean source seams & Faithful gluing under intrinsic or linear conditions & Not a criterion for an arbitrary cover\\
Prescribed local operator algebras & Finite matrix interface; tree bidual path; exact cycle transports & Preserves prescribed models; may forbid a joint realization even if different local models would embed the OMP\\
\bottomrule
\end{tabular}
\end{center}

The finite moment obstruction and the exact effect-extension theorems originated in \cite{moments,shadows}; both appear with their proofs in the public v0.8 text. The Boolean gluing results appeared in v0.2; the signed and bounded-diagram results in v0.5; the simultaneous moment/locality obstruction and two-terminal theorem in v0.6; the finite matrix interface in v0.7; and exact single-cycle transports in v0.8. These are version-specific source attributions, not priority claims. All earlier graph and Boolean results retain their original hypotheses. The finite-tree path theorem here originates in the separately prepared supplement \cite{tree}; it is placed between the two-piece matrix result and the cycle theorem to expose their precise relationship. This is a consolidation with a substantive addition to the fixed-model pasting results, not a new solution of general Problem~8.

\part{Moment representations and the limits of finite tests}
The fixed-source theorem is a compactness statement about one OMP and an unbounded sequence of moment orders. The next source changes with the prescribed order; this change of quantifiers is essential. 
\section{A fixed poset and the quantifiers in the moment test}
Throughout, a weak Hilbert embedding of an orthomodular poset (OMP) means an injective map of its elements to orthogonal projections, preserving bounds, orthocomplementation and sums of orthogonal pairs, including orthogonality of the images. All Hilbert spaces are real or complex, with no dimension bound. Strong ortholattice embeddings, which also preserve arbitrary binary joins and meets, are different. Order reflection is a third condition. Harding--Wang Problem~8 asks about the first notion; Problem~7 treats lattices and Problem~9 allows arbitrary OML targets \cite[Sec.~5]{HW}. Faithfulness here refers to source labels, not a universal operator algebra.
   
Let $P$ be a nontrivial finite OMP. On the real free unital $*$-algebra on selfadjoint symbols $p_a$ impose $p_0=0,p_1=1,p_a^2=p_a,p_{a'}=1-p_a$ and $p_ap_b=0$, $p_{a\oplus b}=p_a+p_b$ for $a\perp b$. An order-$r$ moment is a real normalized symmetric functional on words of degree at most $2r$, positive on $f^*f$ for $\deg f\le r$, annihilating all word multiples of these relations within the degree cutoff (with either adjoint allowed).
\begin{thm}[Fixed source; standard compactness and GNS]\label{fixed}
A weak Hilbert embedding of $P$ exists if and only if there is a $\delta>0$ such that for every $r\ge2$ there exists an order-$r$ moment with $m((p_a-p_b)^2)\ge\delta$ for every unequal pair $a,b$. Moments at different orders need not be prescribed consistently.
\end{thm}
\begin{proof}
For each unequal pair choose a unit vector on which the difference of its images is nonzero. The average of the real parts of the associated vector states has a strictly positive minimum squared separation over all pairs. Restrict it at each order.
Conversely, give words of length at most $r$ the Gram form $\langle u,v\rangle=m(v^*u)$. For $|u|<r$, idempotence gives
$\|p_a u\|^2+\|(1-p_a)u\|^2=\|u\|^2$. Induction gives $\|w\|\le1$ for $|w|\le r$. Every word of length at most $2r$ is $v^*u$ with $|u|,|v|\le r$, so all entries lie in $[-1,1]$. Along increasing orders a diagonal subsequence converges on all words. Its limit is positive on squares, annihilates the full two-sided relation ideal, is normalized, and retains the gap. Quotient by the zero seminorm and complete: left multiplication by $p_a$ is a selfadjoint contraction by the same norm identity, well-defined on the quotient. The defining relations now give an OMP morphism by projections. The vector $[1]$ detects every pair because its squared separation is positive. Complexification gives the complex case.
\end{proof}
This is a standard application of the word-moment method (compare \cite{afls}); no novelty is claimed for compactness or GNS. Neither a common degree for all finite sources nor extension of a given truncated moment follows.

\section{No fixed order of separated moments suffices}\label{obstruction}
The small-side parity method has predecessors such as \cite{gri}; the OMP obstruction, matching gadget and uniform label gaps first appeared in \cite[Thm.~1]{moments}.
\begin{thm}\label{ob}
For every integer $r\ge2$ there is a finite OMP $P_r$ with $O(r^2)$ elements and only three-atom Boolean blocks, admitting a scalar projection model but no weak Hilbert embedding. It has a rational order-$r$ moment with pair separation at least $5/24$ as in Theorem~\ref{fixed}.
\end{thm}
\paragraph{A forced event from planar parity.}
In a simple triangle-free cubic graph with one dangling edge (counted at its sole endpoint), take one atom and its complement per edge and two bounds. An atom lies under a different atom's complement exactly when the edges are incident. Two incident edges have just one common neighboring edge, the third in that star, by triangle-freeness and simplicity. Thus their orthogonal sum is its complement. These sums and complementary pairs give the orthomodular law at every comparison; all blocks are ternary stars. If the graph is plane with an odd number of vertices, any projection model sends the dangling edge to the identity. Indeed the reflections $1-2p_e$ multiply to $-1$ in the cyclic word of each star. Along a spanning tree, rotate scalar words to contract both ends of each tree edge, erasing adjacent equal involutions. In the final boundary word the non-tree edges give a noncrossing pairing: a regular neighborhood of the tree and its complement in the sphere are disks. Read after the unpaired letter and successively erase innermost pairs. The dangling reflection is $-1$. This is planar operator parity \cite{ark}, without a finite trace.
\paragraph{The small-side functional.}
Set $d=3r+6,\ L=2d+3,\ s=100(L+1)$. Join an exterior vertex to every boundary vertex of the $s\times s$ plane square grid; replace each vertex by the cycle of its incident ports in cyclic order, retaining all old edges between their ports. The result $B$ is simple cubic planar and three-edge-connected: the original graph has three edge-disjoint routes from each grid vertex to the exterior and remains connected after deleting one vertex. A cut of size at most two in the truncation either descends to one of the original graph or splits just one port cycle using both cut edges. In the latter case all other cycles lie together after deletion of the split vertex and every port of that vertex has an uncut edge to them, a contradiction. Subdivide one ordinary edge by $v_*$, obtaining $G$, and give $v_*$ a third, dangling port $b$. Its vertex count $M$ is odd. Among ordinary edges the only two-edge cut is $\partial v_*$, and no singleton is a cut, by suppressing $v_*$ in a partition splitting old vertices.
   
For an ordinary cut of size at most $L$, one shore has fewer than $M/8$ vertices. Suppress $v_*$ (which cannot increase cut size); mark every grid row containing a split cycle or a crossing horizontal inter-port edge, and likewise for columns vertically. There are at most $2L$ marked rows and $2L$ marked columns. All intact rows meet all intact columns, together forming a single shore. The other uses only intersections of marked rows and columns, the exterior cycle, and possibly $v_*$. Its size is at most $16L^2+4s+1<M/8$, using $M\ge3s^2$ (grid ports have degree at most four). Write $U_A$ for the unique small shore of an ordinary cut $A$ of size at most $L$.
   
Fix $x_b=\sigma=\pm1$ and charges $\beta_v=-1$ off $v_*$, $\beta_{v_*}=-\sigma$. On signs of ordinary edges define a linear functional on Boolean Fourier characters with $|A|\le L$ by $\ell_\sigma(\chi_A)=\prod_{v\in U_A}\beta_v$ for a cut, zero otherwise. Toggling an ordinary vertex star toggles the charge factor whenever both indices are within range: the small shore toggled at one vertex is still the smaller shore. For $|A|,|A'|\le d$ the Gram entry is zero in different cut-space cosets. Within a coset it factors into two signs: relative to a fixed $A_0$ use the charge products on $U_{A\triangle A_0}$ and $U_{A'\triangle A_0}$. Their symmetric difference has size below $M/4$ and is the small shore for $A\triangle A'$. Thus the Gram form is positive. Average the two charges equally, evaluating the dangling sign accordingly. Single signs are unbiased, all distinct pairs uniform, since the only possible ordinary pair cut has conditional value $-\sigma$. Each star is uniform on the four triples of product $-1$ by its Fourier coefficients. Any at most six signs have nonnegative marginals: their assignment indicators are squares of degree at most six before squaring, and illegal included star patterns have zero mass by the charge relations. No global probability distribution is assumed.
\paragraph{Restoring ternary partitions.}
Replace each macrovertex by a dodecahedron minus one vertex, attaching the old ports to its three former neighbors in cyclic order. The resulting plane graph has $19M$ vertices, is triangle-free (external edges have disjoint terminals), and has $O(r^2)$ labels. A negative external sign selects its terminal. Removing selected terminals leaves $12,12,12,6$ perfect matchings for the singleton and triple selection patterns. These counts and the rational minima below follow from the supplied integer checker: in $G(10,2)$ delete outer vertex zero; terminals are $1,9,10$. On each remaining vertex set, pair its least vertex with each remaining neighbor in turn and recurse, with one matching on the empty set. Every perfect matching is generated exactly once.
   
The dangling projection is forced to be $1$, so injectivity fails. A scalar model exists: set $\sigma=-1$, choose off-tree signs $+1$ and solve from the leaves of a spanning tree of $G$; total ordinary charge $+1$ gives the last equation. Complete each gadget by one admissible matching. For the moments use one independent uniform seed in $\{1,\ldots,12\}$ per gadget, taking each local matching equally often. For fixed seeds each internal bit is a Boolean polynomial of degree at most three in its macro-star signs (arbitrary on even patterns); use external bits $(1-x_e)/2$, complementary bits for coatoms and constants for bounds. Apply $\ell_\sigma$ to the substituted commutative word and average over $\sigma$ and seeds. Rationality, normalization and symmetry follow. Word degree $r$ maps to degree $3r\le d$, guaranteeing positivity. All defining relations except for those at a micro-star hold pointwise. A substituted micro-star relation $H$ obeys $H=(1-\beta_v\chi_{\partial v})H/2$ on the cube since it vanishes on legal patterns. With any allowed word multipliers the charge relation makes its moment vanish: all degrees used are at most $6r+6\le L$. Both left and right contexts are covered.
   
Write $b(u)=\min(u,1-u)$ and $p_e(T)$ for the conditional frequency of edge $e$ in gadget matchings under pattern $T$. Enumeration gives the values of $\tfrac14\sum_T b(p_e(T))$ as $5/24,1/4,7/24,1/3,3/8$ with multiplicities $6,6,3,9,3$. For two distinct internal edges in one gadget, if $q$ is their disagreement frequency averaged over the four patterns, the minimum of $b(q)$ over all 351 pairs is $1/4$. For different gadgets condition on the at most six relevant external signs and the other seed. Both agreement and disagreement probabilities with the resulting fixed bit are at least $b(p_e(T))$ conditionally on the first gadget's pattern. The same argument works against an external bit or a constant. External pairs are uniform. Complementation swaps agreement and disagreement, and a bit and its own complement always disagree. This proves the gap, including the bounds, and completes the proof.

\part{Graph partitions, states and effect extensions}
For graph star presentations, compatibility of the source labels is encoded in the star partitions. This part separates exact projection classifications from signed states, positive operator states and bounded local realizability. None of these weaker notions alone supplies an embedding of an arbitrary source.
\section{An exact graph class: projection separation and order reflection}\label{cubic}
Let $G=(L,R;E)$ be a finite connected simple cubic bipartite graph. Write $P(G)$ for the height-three poset with labels $0,1,e,e'$ for $e\in E$ and proper comparisons $e\le f'$ precisely when $e\ne f$ share a vertex. Every star is a ternary Boolean block. Two incident edges have exactly one common edge-neighbour, namely the third edge in the star, since there are no triangles. Thus orthogonal atom pairs have the required join; besides these only complementary pairs and sums with zero occur, and every proper comparison lies in a Boolean star. This gives an OMP. If there is no four-cycle, two disjoint edges have at most one common neighbour, so all atom joins exist, and dually all coatom meets; hence $P(G)$ is then an OML. In this section \emph{only orthogonal sums} must be preserved, even when this source is a lattice.

\begin{lem}\label{binarycollapse}
If every normalized nonnegative state of a finite OMP is a convex combination of two-valued states, two-valued states witness every label inequality and every directed nonorder that any projection model can witness.
\end{lem}
\begin{proof}
Distinct projections differ on some unit-vector expectation. If $P\not\le Q$, some unit-vector expectation of $P-Q$ is strictly positive: operator order on projections is range inclusion. The corresponding scalar state on the OMP decomposes, so a binary constituent witnesses the same strict inequality. Conversely each binary state is a one-dimensional projection model. Take their orthogonal sum for simultaneous separation.
\end{proof}
For $P(G)$ binary states are perfect matchings. Its states are precisely nonnegative edge weights with each vertex sum one. Hall's condition holds on the positive support by weighing the neighbourhood of each left subset. Subtract the minimum weight on a support perfect matching. If it was less than one, renormalize the remaining weights by the common new row sum and repeat with fewer positive edges. This proves the convex-hull hypothesis of Lemma~\ref{binarycollapse} without requiring that an individual projection model be abelian.

\begin{thm}\label{cubicclass}
The signed edge OMP $P(G)$ admits a weak Hilbert embedding precisely when $G$ has no two-edge cut. It admits an order-reflecting weak Hilbert embedding precisely when $G$ has neither a two-edge cut nor a three-edge cut with both shores larger than one vertex. Each positive case admits a finite diagonal model over either field.
\end{thm}
\begin{proof}
Orient edges from $L$ to $R$. For a vertex subset $X$, subtract the equations at its right vertices from those at its left vertices. Internal terms cancel, giving
\[
 \sum_{e\,\mathrm{out}}P_e-\sum_{e\,\mathrm{in}}P_e
   =(|X\cap L|-|X\cap R|)I,\qquad
 |\mathrm{out}|-|\mathrm{in}|=3(|X\cap L|-|X\cap R|).
\]
In particular there is no bridge. A two-edge cut has one edge of either orientation, and forces those two projections equal. Without such a cut, for distinct edges $e,f$ the endpoints of $e$ remain connected after both edges are deleted. Take a simple path between them and adjoin $e$; on this even cycle perturb the uniform weight $1/3$ by alternating $\pm\epsilon$, $0<\epsilon<1/3$. This changes $e$ in either direction, keeping $f$ fixed. Binary states therefore separate like-signed pairs even directionally. Unlike-signed pairs and bounds are distinguished already by uniform expectations $1/3$ and $2/3$ (and convex decomposition).

A three-edge cut has all edges in one orientation, so its projections sum to $I$ and are pairwise orthogonal. In the absence of smaller cuts both shores are connected. If exactly two members of a nontrivial cut meet at a vertex, moving that vertex across the cut produces a two-edge cut; if all three meet, the vertex forms a whole shore by connectedness. Thus nontrivial three-edge cuts force orthogonality between disjoint edges, a source nonorder.

Conversely suppose both cut obstructions are absent, and put $n=|L|=|R|$. For $\varnothing\ne X\subseteq L$ with $|X|\le n-2$ we have $|N(X)|\ge |X|+2$: equality with $|X|$ contradicts connectivity by counting degrees, and difference one gives a three-edge cut on $X\cup N(X)$ with both shores nontrivial. The same count rules out a deficit. Delete the four endpoints of any two disjoint edges and apply Hall to the remaining graph using the two extras. Hence a matching selects both edges, witnessing $e\not\le f'$ for disjoint indices; for $e=f$ take a matching containing $e$. For the reverse-type nonorders $e'\not\le f$, a constituent of the uniform state omits both edges since the expected sum of their bits is $2/3<1$. Like-signed pairs were handled above and every edge occurs and is omitted. The resulting diagonal model reflects order.
\end{proof}
The two-edge and three-edge conclusions distinguish weak representation from order reflection. They require neither new matching integrality nor a new characterization of classical braces or two-extendability; see \cite[Secs.~1--2]{brace}. A quantum perfect matching, studied in \cite{qmatch}, does not require every pair of different signed OMP labels to be separated. If a cubic bipartite core in \cite{shadows} has the property that every cut of size at most three has a forest shore, its signed OMP has an order-reflecting diagonal model: a forest with $v$ vertices and $c$ components has boundary $v+2c$, which is at least three and equals three only for a singleton. Conversely the distinct modified examples of \cite[Theorems 1 and 2]{scalar} already have binary states separating all nonorders, while admitting no strong Hilbert-lattice embedding. This last contrast follows from the earlier result; it is not a new nonrepresentability claim.

\section{All Boolean events at a star of arbitrary degree}\label{allstar}
Let $G$ be a finite connected simple triangle-free graph of minimum degree at least three. Here the outcomes at a vertex $u$ are \emph{all} subsets of its incident edge set $E(u)$, not just singletons and their complements. Between different stars identify only the common bounds and, for adjacent $u,v$, the singleton $uv$ and its complement. Take the union of local orders and complements and call the result $P(G)$.

\begin{lem}
$P(G)$ is an OMP whose projection morphisms are precisely the star partitions of unity by edge projections. Faithfulness refers to all the named subsets.
\end{lem}
\begin{proof}
A repeated proper label is globally minimal proper or maximal proper; these types are disjoint by the degree assumption. A strict chain cannot change stars at a repeated middle label, proving transitivity of the union order. Two different stars contain both of a pair of distinct proper labels only if these are their common singleton and its complement; these labels remain incomparable in both stars. This verifies antisymmetry and the induced local orders. Comparable labels admit the usual Boolean orthomodular decomposition in a common star. For an orthogonal pair the two labels and their Boolean sum lie in one star. To see that this sum is the global least upper bound, note that a private operand forces any proper upper bound into its own star. If both nonzero operands are repeated and not complementary, they are distinct incident edge atoms through a vertex $u$. A private upper bound must lie at $u$ since no other star contains both edges. A shared proper upper bound is the complement of an edge incident with each operand; this edge must meet $u$, since otherwise the three edges form a triangle. The cases involving a bound are immediate. These arguments prove the OMP claim and show that the star partitions are exactly what projection morphisms preserve.
\end{proof}

For $u\ne v$ let $\delta_{uv}$ be one if $uv\in E(G)$ and zero otherwise. Write $b(J)$ for the number of bipartite connected components of a graph $J$, counting isolated vertices. A graph is \emph{matching covered} here if every edge occurs in a perfect matching. Call it \emph{Birkhoff--von Neumann} (BvN) when its polytope of fractional perfect matchings equals the convex hull of perfect matching vectors. These are classical notions \cite{solid,behrend}; all bipartite instances have the convex-hull equality by the argument before Theorem~\ref{cubicclass}.

\begin{thm}\label{generalstar}
For a matching-covered BvN graph as above, the following conditions are equivalent:
\begin{enumerate}[nosep,label=(\roman*)]
\item $P(G)$ admits a faithful weak Hilbert representation;
\item $b(G-u-v)=b(G)$ for all distinct vertices $u,v$.
\end{enumerate}
Order-reflecting weak representability is equivalent to the extension of every pair of disjoint edges to a perfect matching. In each positive case one can take a finite diagonal representation over $\mathbb R$ or $\mathbb C$. In particular, for connected simple \emph{bipartite} graphs of the indicated degrees, faithfulness is equivalent to being matching covered and $3$-vertex-connected.
\end{thm}

\begin{proof}
Every normalized nonnegative state of $P(G)$ is a fractional matching. Lemma~\ref{binarycollapse} thus applies under the integral-polytope hypothesis. In a bipartite graph not matching covered, either there is no perfect matching at all, or an edge belongs to none; the state decomposition then rules out faithfulness. In what follows all edges occur in matchings.

Fix $u\ne v$ and form a bipartite auxiliary graph $\Gamma_{uv}$ on disjoint copies of $E(u)$ and $E(v)$, joining two choices precisely if they are selected together in some perfect matching. There are no isolated vertices. Write $c(J)$ for component count. We claim
\[
 c(\Gamma_{uv})=1+\delta_{uv}+b(G-u-v)-b(G). \tag{*}
\]
Put $D=\deg u+\deg v$. The projections of matching vectors onto these two lists, repeating $uv$ when present, are the unsigned incidence columns of $\Gamma_{uv}$. The rank of the unsigned incidence matrix of any simple graph $J$ over $\mathbb R$ is $|V(J)|-b(J)$: a vector in the left kernel assigns opposite scalars across edges, leaving one freedom precisely on each bipartite component. Because the sum on the left list is one, the affine dimension of these columns is their linear rank minus one, or $D-c(\Gamma_{uv})-1$.

On the other hand, the barycentre of all matchings is strictly positive on every edge. The affine hull of the fractional polytope is therefore the solution space of the vertex equations $Cx=\mathbf1$ for the full unsigned incidence matrix $C$: any direction in $\ker C$ gives a small signed perturbation of that barycentre. The BvN hypothesis identifies this hull with the matching affine hull. Directions whose two-star projections vanish are exactly zero-extensions of the unsigned incidence kernel of $G-u-v$. The deletion removes two vertices and $D-\delta_{uv}$ distinct edges. Subtracting the two nullities shows that the projected affine dimension is $D-\delta_{uv}-2+b(G)-b(G-u-v)$. Comparison proves (*).

Two events $S\subseteq E(u)$ and $T\subseteq E(v)$ agree on all matchings precisely when their two indicators agree at the ends of every $\Gamma_{uv}$ edge. Such agreements are its component unions. At nonadjacent vertices the source has only the two shared bounds; at adjacent vertices the common edge choice is one isolated edge of $\Gamma_{uv}$ and the source also shares this singleton and its complement. Thus there are no unintended equalities exactly when there are $1+\delta_{uv}$ components for each pair. This proves the equivalence using (*); distinct local events are separated since each edge occurs. In the bipartite case deletion must leave one connected component for all pairs, which is equivalent to $3$-vertex-connectivity under the stated assumptions (a cut vertex has at least two remaining components, each of size at least two by the minimum degree).

For order reflection, disjoint edge atoms are not orthogonal in the source, so reflection and Lemma~\ref{binarycollapse} require a matching selecting both. Conversely, let $p\not\le q$. Some edge $e$ of $p$ and edge $f$ of $q'$ must coincide or be disjoint in the graph: otherwise every such $e$ is orthogonal in $P(G)$ to every such $f$, so joining the mutually orthogonal $f$'s and then the $e$'s gives $p\le q$. A matching selecting both $e$ and $f$ witnesses $p=1,q=0$. This proves reflection, including injectivity.
\end{proof}

\paragraph{Two obstructions that edge counts miss.}
Identify two copies of $K_{4,4}$ on just one common edge $uv$ and its endpoints, retaining it once. Every edge extends to a matching: take a matching of its copy containing it and a matching on the other copy with $u,v$ deleted. The graph is $4$-edge-connected: every nontrivial cut splits at least one $K_{4,4}$. But deleting $u,v$ leaves two $K_{3,3}$ components. The three-edge event at $u$ leading into the first residual component and its counterpart at $v$ are distinct private labels with equal values in every model. This illustrates why in higher degrees it is not enough to track equality of individual edges.

The Wagner graph on $\mathbb Z/8$ has the cycle edges $i(i+1)$ and four antipodal edges. It is matching covered by the antipodal and alternating cycle matchings, triangle-free and nonbipartite. It is BvN: at an extreme fractional matching its positive incidence columns are independent. A leaf of its support forces an isolated edge of weight one. Every other support component has minimum degree two and at most as many edges as vertices by independence, hence is a cycle. An even cycle has dependent columns; an odd one has weight $1/2$ on every edge. This standard extreme-point description \cite{behrend} would require an even number of odd cycles to cover an even vertex set. Two disjoint odd cycles are impossible here since each has length at least five. Hence all extreme points are matchings. The graph is $3$-vertex-connected: up to symmetry, deleting $0,k$ with $k=2,3,4$ leaves two cycle paths joined by $15$, and adjacent deletions leave one path. Nevertheless deleting $0,4$ gives a bipartite three-rung ladder. In fact edges $01$ and $45$ have identical values in all models: a matching using $01$ and $43$ would leave vertices $2,5,6,7$; vertex $2$ would require $26$ and then $57$ is unavailable. Rotating by four excludes $07$ together with $45$. The antipodal choice $04$ omits both displayed edges. This is not a claim of priority for mutual dependence of matching edges \cite{equiv}.

The rank and polytope ingredients and the classical extension property for matchings are not new \cite{brace,behrend,solid,equiv}. We use the projected dimensions to test equality of arbitrary Boolean star events in an OMP, rather than existence of a perfect matching or a nonzero projection assignment. No priority claim for (*) as a graph invariant is made.

\subsection{A native obstruction without integrality}\label{native}
For each vertex $w$ in a projection model, let $A_w$ be the real span of its incident projections in the self-adjoint operators. This is the diagonal algebra of that finite partition; different star algebras need not commute.
\begin{thm}\label{nativeob}
In any projection model in which all edges have nonzero projections, with no hypothesis on matchings,
\[
 h_{uv}:=\dim_{\mathbb R}(A_u\cap A_v)\ \ge\ 1+\delta_{uv}+b(G-u-v)-b(G).
\]
Faithfulness forces $h_{uv}=1+\delta_{uv}$. If $G$ is matching covered and the matching vectors affinely span the degree-equation space $Cx=\mathbf 1$, then faithfulness is equivalent to $b(G-u-v)=b(G)$ for all pairs, and a finite diagonal model attains every displayed lower bound. No converse for order reflection is asserted under affine span alone.
\end{thm}
\begin{proof}
A nonzero star partition has linearly independent projections if each of its members is nonzero. Its projections as an algebra are all subset sums. The intersection of the two finite real diagonal algebras is itself spanned by projections: on each element, apply the Lagrange polynomials selecting its finitely many distinct real values. Every such spectral projection belongs to both star algebras, hence represents two actual star events. In a faithful model they must be the same source label. This leaves just the common bounds and, for adjacent vertices, the common edge and its complement, with that edge neither zero nor one. Thus $h_{uv}=1+\delta_{uv}$ in the faithful case.

Put $V=A_u+A_v$, so $\dim V=D-h_{uv}$. The restrictions of unit-vector functionals to $V$ affinely span a space of dimension $\dim V-1$: a self-adjoint operator with constant expectation $c$ on all unit vectors is $cI$, by real or complex polarization. Expectation on both incident edge lists identifies this span faithfully, since those projections span $V$. Every such vector of expectations belongs to the projection of $Cx=\mathbf1$. The dimension of this last affine image, computed as in (*), is $D-\delta_{uv}-2+b(G)-b(G-u-v)$, even without any matching model: a starting solution is the expectation in the assumed model. Comparing dimensions gives the inequality.

Under the stated affine-hull hypothesis, the matching pair graph again has the component count (*) because that calculation used only affine dimensions. In the diagonal model the common functions are exactly those constant on each component, hence equality in the displayed lower bound holds simultaneously. As $c(\Gamma_{uv})\ge1+\delta_{uv}$, the native necessary condition and the diagonal sufficient condition coincide. No pairwise commuting or common joint measurement assumption on the original quantum model was needed.
\end{proof}

By the classical matching-rank theorem \cite{elp}, a matching-covered graph has matching-polytope dimension $|E|-|V|+1-r$, where $r$ counts bricks in its tight-cut decomposition (not the bipartite-component count $b$). In particular a connected nonbipartite graph with exactly one such brick has full affine hull. This uses the known dimension theorem, not a new graph decomposition.

For an explicit strict comparison, take the Petersen graph with outer edges $e_i=a_i a_{i+1}$, inner edges $f_i=b_i b_{i+2}$, and spokes $a_i b_i$, indices modulo five. Besides the matching of all spokes, numbered $\infty$, take $M_i$ consisting of spoke $i$, edges $e_{i+1},e_{i+3},f_{i+1},f_{i+2}$. The sets of matching indices selecting each edge are the fifteen distinct pairs: $\{\infty,i\}$ for spoke $i$, $\{j-1,j-3\}$ for $e_j$, and $\{j-2,j-1\}$ for $f_j$. Thus the $15$ atom images are distinct two-subsets of a six-set; their complements have size four, proving faithfulness. The six matching columns are linearly independent since $c_i+c_j=0$ for every pair implies all coefficients vanish. Their affine dimension five fills the degree-equation space, of dimension $15-10$. But weight $1/2$ on both five-cycles and zero on spokes cannot be a matching mixture, since no matching omits all spokes. The affine-hull hypothesis is therefore genuinely weaker than BvN. This does not determine least Hilbert dimension or order reflection for this example.

\section{Two Boolean blocks and signed extension}\label{signed}
A signed state is a normalized, finitely additive real functional on orthogonal sums; unlike an ordinary state it need not be nonnegative. Positive simultaneous extension for two Boolean subalgebras has already been investigated by Bure\v{s}ov\'a, Pt\'ak and \v{S}evic \cite{priorstates}. For ordinary states, Bure\v{s}ov\'a--\v{S}evic characterize extension of every pair subject to cross-order inequalities by the $0$--$1$ distinguishing property \cite{newstates}. We instead prescribe agreement only on the intersection; the extension may be signed and is realized in the given projection model.

\begin{thm}\label{rankextension}
Suppose $j:P\longrightarrow\mathrm{Proj}(H)$ is a weak embedding and $B,C$ are finite Boolean subalgebras, with $b,c$ atoms respectively and $d$ atoms in $D=B\cap C$. Every pair of normalized signed states on $B,C$ agreeing on $D$ is represented simultaneously by $p\mapsto\mathrm{Tr}(Tj(p))$, with $T$ self-adjoint of trace one and rank at most $b+c-d$. The source and target need not be finite. Positivity of $T$ is not required.
\end{thm}
\begin{proof}
For compatible events $p=e\oplus g$, $q=f\oplus g$ in a Boolean block with $e,f,g$ mutually orthogonal, the join $e\oplus f\oplus g$ is the genuine source join: any common upper bound bounds all three summands. Dually for meets, so $D$ is Boolean. The real linear span $A_B$ of the $j(B)$-atoms is a coordinate algebra with $b$ coordinates; faithfulness is used here. Its projections are exactly the images of events of $B$. The common algebra $A_B\cap A_C$ is spanned by its projections, by polynomial interpolation on the finitely many values of each element. Its projections are exactly $j(D)$ by injectivity, so $A_B\cap A_C=A_D$. Hence the two functionals agree on the intersection and define one real linear functional on $W=A_B+A_C$, of value one at $I$. Unit-vector expectations span $W^*$ by polarization. Express the functional in a basis of at most $b+c-d$ such expectations. The coefficients sum to one, so the same linear combination of the associated rank-one projections gives $T$.
\end{proof}
Even for two distinct nonorthogonal real line bases, a positive density operator cannot assign probability one to distinct lines in the two bases; this fixed-target observation does not preclude a positive abstract state on the horizontal sum.

For finite $P$, let $U$ be the real vector space on symbols $[p]$ modulo $[0]=0$ and $[p\oplus q]=[p]+[q]$ for every orthogonal sum. Write $E_A$ for the span of the symbols of $A\subseteq P$. Signed states are precisely linear functionals with value one at $[1]$.
\begin{lem}\label{pairtest}
For nontrivial finite $P$ the following are equivalent.
\begin{enumerate}[nosep,label=(\roman*)]
\item Every intersection-consistent pair of signed states on finite Boolean subalgebras extends to a signed state of $P$.
\item The same holds for maximal blocks and just their pairs of consistent binary atom evaluations. A block may be paired with itself.
\item For each maximal block $B$ its atom symbols are independent, and for every pair of maximal blocks $E_B\cap E_C=E_{B\cap C}$.
\end{enumerate}
\end{lem}
\begin{proof}
(i) implies (ii). On each atom of $B\cap C$, prescribed signed row and column weights of equal total are marginals of a signed matrix: put all but the last row masses in the last column and all but the last column masses in the last row, then fill the remaining entry. These matrix entries across all common atoms have total one, expressing the local pair as an affine combination of consistent binary evaluations. Consequently (ii) gives all maximal signed pairs. Adding and subtracting multiples of one consistent normalized pair gives the same extension for any common total, including zero. Duality on one block gives independence; on two, the map from the vector-space sum amalgamated over $E_{B\cap C}$ to $E_B+E_C$ must be injective, since all coherent functionals extend. This is (iii). Now let $A\subseteq B,A'\subseteq C$. Their span intersection lies in $E_D$, $D=B\cap C$. Inside the free coordinate algebra of $B$, the intersection $E_A\cap E_D=E_{A\cap D}$ by polynomial interpolation of spectral indicators; similarly in $C$. Intersecting once more inside the coordinate algebra on $D$ yields $E_A\cap E_{A'}=E_{A\cap A'}$. Thus consistent functionals extend linearly on the sum and thence to $U$. This argument requires no algebra product on $U$.
\end{proof}
\begin{cor}\label{affconverse}
If the global binary states are nonempty and affinely span all normalized signed states of a finite $P$, weak Hilbert embeddability, condition (i) of Lemma~\ref{pairtest}, and weak embeddability into a finite Boolean algebra are equivalent.
\end{cor}
\begin{proof}
Theorem~\ref{rankextension} gives necessity. For unequal labels $p,q$ in blocks $B,C$, some atom of $B$ and atom of $C$ below the same atom of $D=B\cap C$ distinguish their indicators. Otherwise both would be the same union of common atoms. Extend these two local binary evaluations to one signed state by the lemma. A global binary state in an affine decomposition then distinguishes them. Evaluation on all global binary states gives a finite Boolean model, also a diagonal Hilbert model. Affine coefficients may be negative, so this proves no order reflection.
\end{proof}

\section{Marginal dimensions, separation, and their limits}\label{marginal}
For the graphs of Section~\ref{allstar}, assume that the normalized signed degree equations are consistent. A signed state is exactly a real edge vector with sum one at every vertex. Every maximal Boolean block is one star: refine each atom of any subalgebra into constituent edges. These edges are pairwise orthogonal and therefore pairwise incident; triangle-freeness puts them in a common star, and their sums there recover each atom. Every full star is maximal.
\begin{thm}\label{codim}
For a nonempty proper set $S$ of vertices, the affine codimension of globally extendible signed marginals inside the normalized star lists agreeing on overlaps is
\[
                         b(G-S)-b(G).
\]
Here $b$ counts bipartite components, including isolated vertices. For given locally compatible weights $x$, set $h_w=1-\sum_{e=wv,\ v\in S}x_e$ on the remaining vertices. Extension holds exactly when $h$ has equal shore sums on each residual bipartite component (including zero at an isolated vertex).
\end{thm}
\begin{proof}
Let $J$ be the edges touching $S$. The rows of the incidence matrix restricted to vertices of $S$ and columns $J$ have full row rank: in any dependence its values alternate along edges within $S$ and vanish at each end in $S$ of a boundary edge. Every component of $G[S]$ meets the boundary since $G$ is connected. Local affine dimension is therefore $|J|-|S|$. The kernel on the translation space of the full restriction consists of zero extensions of the incidence kernel on $G-S$. Subtract the two nullities using $|E|-|V|+b$ to obtain the stated codimension. The orthogonal complement of the residual incidence image consists of alternating constants on bipartite components and zero elsewhere; this proves the specific test. The underlying incidence rank is classical; compare \cite{behrend}.
\end{proof}

\paragraph{A 128-element separation.}
Take the Petersen graph $H$ and a disjoint cube $C$. Choose nonadjacent vertices $u,v$ in $H$. Join $u$ to the opposite cube vertices $000,111$ and $v$ to $110,001$, marking the even-parity ends $+$ and the odd ends $-$. This connected triangle-free graph has two vertices of degree five, four of degree four and twelve of degree three. Counting bounds, shared edges and complements, and private star events gives $2+2(31)+40+24=128$.

The cube shore sums give $x_{u+}-x_{u-}+x_{v+}-x_{v-}=0$. Giving both $+$ connectors mass one locally violates this even signed, although the two stars share only bounds. In a projection model $P_{u+}-P_{u-}=P_{v-}-P_{v+}$; taking positive parts (the two terms on each side are orthogonal) identifies two distinct atoms. Nevertheless ordinary states separate all events, as follows. Start with weight $1/3$ on old edges and zero on connectors. Put the same small $\epsilon>0$ on each connector. The required internal degree corrections are solvable: $H$ is connected nonbipartite and the cube has two reduced degrees per shore. Scale fixed corrections at $\epsilon=1$; all weights become positive for sufficiently small $\epsilon$. Thus ordinary states have the same affine hull as signed states.

Except for deleting $u,v$ together, any two-vertex deletion remains connected nonbipartite. The cube stays connected: use opposite square layers, either one intact or each with at most one deletion and an intact vertical edge. For $H=KG(5,2)$ the deletion types under permutation are $12,13$ and $12,34$. For the first, a spanning path is $24,35,14,25,34,15,23,45$ and an odd cycle $14,23,15,24,35$. For the second take path $13,25,14,35,24,15,23,45$ and cycle $13,24,15,23,45$. With fewer deletions connectivity and an odd cycle persist. Unless both hosts are removed some connector survives. With precisely $u,v$ deleted the cube contributes one bipartite component. Theorem~\ref{codim} therefore gives full local pair extension except at $u,v$. For those two stars the independent cube contrast is the only extra equation. If two subset indicators have the same evaluation there for all global states, the coefficient vector on the $u$ side must be
$\alpha\mathbf1+\lambda(1,-1,0,0,0)$. A nonzero $\lambda$ gives three distinct values, impossible for a subset indicator. Thus both indicators are constant with the same value. On all other pairs coherent binary evaluations distinguish unequal labels as in Corollary~\ref{affconverse}. Signed separation implies ordinary separation by the positive point. No minimality is claimed.

\begin{thm}\label{width}
For every $r\ge1$ there is a finite OMP of block rank $4r$ on which every compatible list on fewer than $4r$ maximal blocks extends to a signed state, yet a binary list on $4r$ blocks does not. Ordinary states separate all labels, but there is no unital Hilbert projection model, even noninjective. At $r=1$ the OMP has $352$ elements and satisfies Lemma~\ref{pairtest}(i) on all Boolean subalgebras.
\end{thm}
\begin{proof}
Replace each vertex of $K_5$ by a copy of $K_{4r,4r-1}$. Its larger shore consists of ports, grouped into $r$ per other gadget. For each original edge match its two port groups. The result is simple, triangle-free (external links form a matching and internal ports lie on one shore), regular of degree $4r$, with $n=40r-5$ vertices and $2rn$ edges. Its star OMP has $2+4rn+n(2^{4r}-2-8r)$ elements. After fewer than $4r$ vertex deletions, each gadget retaining both shores is connected. If they all do, the macrograph is $K_5$ with $r$ parallel edges per pair minus at most $4r-1$ edges. Disconnecting it takes at least $4r$ edges, and a bipartite subgraph retains at most $6r$ of its $10r$ edges. Connectedness lifts; a bipartite coloring of the lift would give each gadget's ports one color and hence color the macrograph. The exceptional case deletes an entire $4r-1$ socket shore of one gadget. Its ports still attach to the intact four-gadget core, which is connected nonbipartite by the same color argument. The graph without deletions also is nonbipartite. Theorem~\ref{codim} now gives the extension. For sharpness, prescribe all neighbors of one vertex to select the edge leading to it. These neighbors are pairwise nonadjacent, but the prescribed incident sum is $4r$. Signed states separate since any two unequal events can be distinguished on at most two blocks; the strict interior point $1/(4r)$ gives ordinary separation. Lemma~\ref{pairtest} applies at $r=1$, even without nonempty binary states.

In any projection model, summing port partitions in a gadget and subtracting socket partitions leaves the external projections summing to $I$. Such projections are pairwise orthogonal, by evaluation on each individual range. Summing the $r$ external projections for each old edge gives an orthogonal partition at every $K_5$ vertex. This contradicts the operator proof of \cite[Lemma~6.3]{qmatch}, valid without traces in arbitrary dimension: for disjoint edges $e,f$ insert the star identity of the fifth vertex between $P_e,P_f$. Every summand vanishes on the left or right, so all distinct edge projections are orthogonal. Multiply $P_e$ by a nonincident vertex identity to obtain $P_e=0$ for all $e$.
\end{proof}
\paragraph{What this width measures.}
For nonbipartite $G$, Theorem~\ref{codim} identifies the first signed failure width with the least number of neighbors outside a nonempty proper connected induced bipartite vertex set: deletion of those neighbors isolates it, and every residual bipartite component arises from such a separation. For bipartite $G$ it is the vertex connectivity, since failure requires at least two residual components. The positive example $P(K_{4r,4r})$ has exactly the same width $4r$, including the binary witness above, and embeds by perfect matchings. Already $P(K_{3,3})$ shows that three-block extension is not necessary for representability. Thus these are not a hierarchy of necessary conditions: tests on arbitrarily many but bounded maximal contexts remain insufficient, with growing rank in Theorem~\ref{width}. For three or more nonmaximal Boolean subalgebras pairwise compatibility alone is not asserted sufficient for our family.

The $352$-element example has no binary state: it would give a perfect matching on $35$ vertices. Even requiring at least one binary state in Lemma~\ref{pairtest} does not replace the affine spanning in Corollary~\ref{affconverse}: take its product $P\times\mathbf2$. A maximal block has the form $B\times\mathbf2$, since projection of a Boolean partition onto $P$ remains an orthogonal partition after omitting zeros. A consistent maximal pair fixes the second central atom at weight $\beta$ and the first-coordinate stars at total $1-\beta$. Their extension follows from the homogeneous version of Lemma~\ref{pairtest}'s proof, also for zero total; add $\beta$ on the second coordinate. Thus all subalgebra pairs extend. The second coordinate supplies a binary state, but in any faithful model the nonzero range of the first central unit would carry a unital representation of $P$.

\section{What positive operators can extend}\label{ext}
A projection representation is an operator state, but the converse fails: a positive unital orthogonally additive map can assign non-idempotent effects. For the ternary edge diagrams of a simple cubic graph of girth at least five the signed poset is in fact a height-three OML: the girth excludes two different common neighbors for a pair of nonincident labels, supplying all the lattice operations as in \cite[Sec.~1]{scalar}. Each positive operator state on it is exactly an assignment $0\le A_e\le I$ with every star summing to $I$; no pairwise commutativity is imposed. The underlying strong-lattice nonrepresentation theorems in \cite[Thms.~1,2]{scalar} use extra rows and do not give weak nonembedding here. In the following source result $G$ is a finite connected simple cubic bipartite graph, of girth $g$, with the property that every edge cut of size $<g$ has a forest shore. Examples of arbitrarily high girth are described in \cite[Sec.~1]{scalar}, using \cite[Thm.~17]{ns}.
\begin{thm}[Two exact effect shadows {\cite[Thms.~1,3]{shadows}}]\label{states}
(i) For each $k$, when $g$ is sufficiently large, any bounded subortholattice $S$ generated by at most $k$ elements in the edge diagram $L(G)$ is contained in a full Hilbert-representable forest sublattice $F$ such that
\[
 \mathrm{St}_H(F)|_S=\mathrm{St}_H(L(G))|_S
\]
for every real or complex $H$, with $F$ independent of the state and $H$.
(ii) For fixed $r$, delete $r$ disjoint edges and add separate terminal labels at their $2r$ endpoints. If $g$ is sufficiently large and the endpoints are sufficiently separated in the remaining graph, their assigned effects $T_v$ extend to all rows if and only if
$\sum_{v\ {\rm left}}T_v=\sum_{v\ {\rm right}}T_v$,
summing over terminal vertices on each shore.
\end{thm}
\begin{proof}
We detail the correction argument; the graph localization used is \cite[Lem.~1]{scalar}: in loop length $>2l$ any $l$ labels lie in a full representable forest and their bounded generated orthosublattice has at most $4l$ underlying labels. Orient edges from left to right. A real vertex deficit $h$ of total zero can be removed using flows of magnitude $\le c$ on designated free edges exactly when $|h(X)|\le c|\partial_{\rm free}X|$ for every vertex subset $X$ (opposite directed arcs with capacity $c$, finite max-flow/min-cut). In particular, if at most $f$ edges are forbidden, $\|h\|_1\le2,\|h\|_\infty\le\eta$, each support vertex belongs to a free component with $>f$ vertices, and
\[
 2/c+f<g,\qquad (2/c+f)\eta\le c,
\]
then such flows exist. For free boundary size $b\ge 2/c$ this follows from the mass bound. Otherwise a full cut of size $\le b+f<g$ has a forest shore with at most $b+f$ vertices (a forest of $v$ vertices in $a$ components has cubic boundary $v+2a$). For $b>0$ this shore's absolute deficit is $\le c\le cb$ and either shore suffices. For $b=0$ it contains only whole free components and is too small to hit the support. This includes empty shores.
   
For (i), if $S$ has no proper label, use the constant assignment $I/3$. Otherwise take the $\le4k$ edges supporting all its proper labels and form their vertex core. For integer $R\ge10$ put $N=4k(4R+12), B=3N, f=9N, c=1/(9B)$. Choose $R$ such that $(18B+f)2^{1-R}\le c$ and $2^{\lfloor(R-3)/2\rfloor}>f$, then take $g>100N+100R+100$. Join core components of minimum mutual distance whenever that distance is $\le4R+8$, inserting a shortest path, and take induced edges. At most $4k-1$ merges occur; hence total size $\le N$, so no cycle. The components now have disjoint radius-$(R+2)$ tree collars by girth and separation. Include all edges incident to the core in one full representable forest $F$ using localization, and copy their effects from any supplied operator state on $F$. The $p\le B$ outgoing branches ($p>0$) have starting effects $D_j=I/3+H_j$, $\|H_j\|\le2/3$. At each of $R$ outward steps assign $(I-A)/2$ to both outgoing edges at a vertex with incoming value $A$, then set all remaining edges to $I/3$. The $l$th updated value is $I/3+(-1/2)^lH_j$. After two steps values lie between $I/4$ and $I/2$ and remain there. Freeze core-incident edges and the first updates; at most $f$ edges are frozen. The resulting signed row deficit is $\sum_j h_j H_j$; each $h_j$ has constant sign and magnitude $2^{-R}$ on the $2^R$ endpoints of its branch and is zero elsewhere. Its sum is $s_j=\pm1$. The total signed operator deficit vanishes by bipartiteness and equal shore sizes, so $\sum_j s_jH_j=0$. Subtract $s_j|h_1|$ from each $h_j$, obtaining total zero, mass at most 2 and maximum $2^{1-R}$ without changing the combined deficit. Each support vertex has a free tree ball of radius $\lfloor(R-3)/2\rfloor$ with more than $f$ vertices. Our scalar criterion gives flows $z_j$; add $\sum_jz_jH_j$ on each free edge. This selfadjoint correction has norm $\le(2/3)pc<1/4$ and corrects the rows exactly. Positivity is retained, the row sums force each value $\le I$, and the prescribed values on $S$ are unchanged. Restriction gives the other inclusion.
   
For (ii) the difference of the shore sums is the necessary terminal law. Conversely start at the terminal vertices, putting $(I-T_v)/2$ on each of their two ordinary outgoing edges. There are $p=4r$ branches. Use the preceding $R$ updates and the same scalar correction with $f=13r$ (deleted, root and first-update edges), $c=1/(9p)$, choosing $R$, then girth and separation to satisfy the two inequalities, the free-ball size and disjoint tree collars. The signed total of the operator deficits is zero precisely by terminal balance. Outer endpoints are at distance $R+1$ from the terminal set even in the original graph: any use of a deleted edge first reaches a terminal. Thus the required free balls exist, and the same estimate completes the extension. It is an effect extension, not a projection dilation or preservation of every coordinate of a given forest state.
\end{proof}
\paragraph{Comparing the negative and positive results.}
The families in Theorems~\ref{ob} and~\ref{states} are different. An odd planar graph with a dangling edge yields a forced projection collision. A bipartite cubic graph with no dangling edge admits complete local effect extensions; its strong embedding status does not follow. In particular one cannot transfer the negative conclusion merely by equating two local shadows. The later Boolean and operator interface sections construct projections themselves, under separate structural hypotheses on the overlap of pieces.

\section{Fixed rank: every bounded diagram can look Boolean}\label{localdiagram}
The extension questions above prescribe global scalar states with local values. Here the quantifiers change: one asks only for a Boolean representation of the named part, not an extension to a model of the entire source. Distinct diagrams may use incompatible models.
\begin{thm}\label{highgirth}
For any positive integers $m,g_0$ there exists a finite OMP of block rank three, of block-adjacency girth at least $g_0$, with a strictly positive ordinary state, but with no unital projection model on any nonzero real or complex Hilbert space. Every set of at most $m$ named elements nevertheless embeds into a finite Boolean algebra preserving and reflecting the visible order and orthogonality, and preserving visible bounds, complements and orthogonal sums. In particular every sub-OMP of that size has an order-reflecting weak Hilbert embedding. Rank three is optimal; a rank-four version also holds.
\end{thm}
\begin{proof}
For the cubic macrograph take three disjoint copies of $K_4$, subdivide edge $12$ of each by $t$ and join each $t$ to a common new vertex $z$. If star projections resolved $I$, write $U,V,R$ for the projections of $1t,2t,34$ in one branch. Adding the identities at $1,2$ and subtracting those at $3,4$ gives $U+V=2R$. Since $U\perp V$ at $t$, the left side is a projection; idempotence forces $R=0$ and then $U=V=0$. The bridge $tz$ carries $I$, impossible in all three branches. This is an explicit instance of the planar dangling obstruction of Section~\ref{obstruction}. The macrograph need not itself define an OMP. For the four-regular macrograph take the obstructed $K_5$ as above.

Put $d=3$ or $4$ and $g>\max(2m,g_0,4)$. Choose a finite connected simple bipartite $d$-regular graph $Q$ of girth at least $g$. Indeed Erd\H{o}s--Sachs \cite{es} give finite regular graphs of arbitrarily high girth; take a connected component of the bipartite double cover. A cycle projects to a nonbacktracking closed walk, so no shorter cycle is introduced. Delete one vertex $v$ of the second shore of $Q$. Its $d$ neighbors in the first shore are the ports. Each component $J$ of $Q-v$ receives at least one edge from $v$; their number in $J$ is $d$ times the difference of its shore sizes by summing degrees. Their total is $d$, so the gadget remains connected. Distinct ports have internal distance at least $g-2$, since that path together with their two edges to $v$ forms a cycle.

Put a gadget at each vertex of the original graph. Assign its ports to the incident edges and join the paired ports. The resulting graph $G$ is finite simple connected $d$-regular. Any internal cycle has length at least $g$. Any cycle crossing a gadget has at least two external edges and an internal path between distinct ports, hence length at least $g$. Each gadget has one more vertex on the port shore. Subtracting the two sums of star identities therefore enforces a partition of $I$ on its external links, recovering the impossible macrograph. The triangle-free full-star lemma gives the claimed OMP $P(G)$, whose block adjacency graph is $G$. Uniform weight $1/d$ on edges gives positive weight to every nonzero label.

For any list $X$ of at most $m$ labels, include in $T$ \emph{every} star containing a nontrivial named label. Such a label is private or occurs in two stars, so $|T|\le 2m$ and $G[T]$ is a forest. Process one rooted tree at a time. The next star meets previous labels only in a four-element edge algebra $F$ at its parent, or just the bounds for a new root. Amalgamate the previous finite Boolean ambient algebra and the next Boolean star over $F$: use as atoms the pairs of their atoms below the same $F$-atom and embed by inverse coordinate images. The two algebras have precisely $F$ in common, since equality of the images of two sets forces both indicators constant on each full rectangular fiber. Thus no unintended label identification is introduced.

There is also order interpolation: if an old cylinder lies in a new one, the sum $h$ of those $F$-atoms touched by the former has old label $\le h\le$ new label in the respective Boolean algebras. This $h$ is an actual common source label. Inductively the old comparison holds in $P(G)$, as does the local new one, and hence their composite; reverse mixed inclusions work symmetrically. Each step thus reflects order on all processed labels. For $X$ itself, every true order or orthogonality with proper operands and every named orthogonal sum occurs in some included star; complement and the cases involving bounds are immediate. This gives preservation as well as reflection of order. Testing order against the actual complement, present in the auxiliary union even if not named, also reflects orthogonality. A union of processed stars is not assumed to be a sub-OMP with all ambient operations. No reflection or preservation of arbitrary nonorthogonal meets and joins is implied.

Finally, if every maximal Boolean block of a finite OMP has at most two atoms, no orthogonal nonzero pair other than complements exists: otherwise the pair and its nonzero remainder give three orthogonal summands of the unit. Choose an independent Boolean bit for each proper complementary pair, mapping its two labels to that bit and its complement. This is a finite faithful Boolean representation (the two-element source requires no bits).
\end{proof}
A local Boolean distinction from global \emph{injectivity} already follows from the commutative construction of \cite{moments}: for $m$ fixed labels use sufficiently high order, and take the indicators of the $2^m$ assignments to these bits. Their squared expectations in the Boolean algebra are nonnegative and sum to one; all visible relation failures have zero mass and the squared gaps distinguish labels. Equivalently this calculation can be made after the finite substitutions in Section~\ref{obstruction}, taking its degree budget sufficiently high. That earlier family did have a scalar unital representation. Theorem~\ref{highgirth} instead excludes even a noninjective unital model, simultaneously retaining rank three, unbounded girth, a strictly positive state, and order-reflecting Boolean models of the bounded partial diagrams. This proof alone gives neither coherence nor a moment bound; Theorem~\ref{simult} selects a different macrograph and a controlled socket to retain separated moments. Hypergraph girth and finite stateless examples have their own literature; see \cite{hypergraph}. We make no priority assertion for arbitrary local--global separations.

\section{A three-arm obstruction with separated moments}
A scalar representation in Theorem~\ref{ob} need not disappear merely because it identifies labels. To exclude even that possibility while retaining the moment test, we join three copies of its dangling-edge diagram.
\begin{thm}\label{three}
For each $r\ge2$ a finite cubic star OMP of size $O(r^2)$ has a rational commutative order-$r$ moment with gap $5/36$ on every pair of unequal labels, but no unital projection model on any nonzero real or complex Hilbert space.
\end{thm}
\begin{proof}
Attach the free ends of the three distinct dangling edges $B_i$ of three disjoint copies from Theorem~\ref{ob} to one new vertex. There is no new cycle through that vertex, so the resulting graph is simple, cubic and triangle-free. The old complement labels supply the new star's doubletons. In every actual model the planar parity calculation forces $B_i=I$ in each branch, contradicting the new partition at the center.

The construction in Section~\ref{obstruction} supplies normalized commutative moments $M_\sigma$ on one branch for each \emph{fixed} dangling sign $\sigma=\pm1$, with $B=(1-\sigma)/2$. Their equal mixture has pair gap $5/24$. Positivity already holds at each sign: the small-shore charge product yields a rank-one positive Gram on each cut coset before the signs are averaged. The matching seed substitution on the dodecahedral gadgets uses degree at most $3r$ for squares and at most $6r+6$ for the relation checks, including both multipliers, within the cut degree budgets. Consequently the two fixed-sign functionals separately satisfy all moment axioms, with the dangling bit fixed in mixed words.

Choose $J$ uniformly from $\{1,2,3\}$, set $\sigma_J=-1$ and the other two signs to $+1$, then use the product of the three corresponding moments. The total-degree-$r$ Gram is a principal restriction of the tensor product of their three positive Grams. Every old relation with multipliers is killed in its own branch, and the central star relations hold at each choice of $J$ because $B_i=1_{J=i}$. Averaging gives a normalized rational positive moment. The marginal on any one branch dominates $2/3$ times the old equal mixture on squares, so the within-branch gap is at least $5/36$, including comparison with bounds.

Given $J$, bits in different branches have product one-bit laws. An internal gadget bit $e$, given its local sign pattern $T$, is sampled by a separate matching seed with conditional probability $p_e(T)$. In the old equal mixture of signs, the four legal patterns are equiprobable and the matching table in Section~\ref{obstruction} gives $\frac14\sum_T\min(p_e(T),1-p_e(T))\ge5/24$. The new marginal pattern law dominates $2/3$ times that old law pointwise (fixed-sign pattern indicators are idempotent squares of bounded degree). Even after specifying $J$, the other branch's bit and $T$, agreement and disagreement each have probability at least this conditional ambiguity; averaging yields $5/36$. An ordinary nondangling macroedge bit is fair at either sign because a singleton is not a cut. Finally the two different dangling bits agree with probability $1/3$ and disagree with probability $2/3$. Complementations preserve or swap these bounds. These cases exhaust the edge, coedge and bound labels; a bit and its complement have squared gap one.
\end{proof}

\section{One diagram with arbitrary girth, local order and separated moments}
\begin{thm}\label{simult}
For any $r\ge2$ and $m,g_0\ge1$, there is a finite cubic star OMP of size $O_{m,g_0}(r^2)$ with a strictly positive ordinary state and block girth at least $g_0$. Every set of at most $m$ named elements has an order- and orthogonality-reflecting finite Boolean model of its visible bounds, complements and orthogonal sums. It has a rational commutative order-$r$ moment of pair gap $5/72$, but no nonzero unital Hilbert projection model. The gap is independent of all three parameters; the size coefficient and the source need not be.
\end{thm}
\begin{proof}
Choose $g>\max(2m,g_0,4)$. We construct a cubic socket graph with a suitable matching distribution. In the radius-$g$ ball of the tree of reduced words in three involutions, extend each color matching to an involution by fixing unmatched vertices. Their finite permutation group $K_0$ has no nonempty reduced relation of length at most $g$: applied to the root the word reaches a different vertex. Write the colors $A,B,C$. Choose an even $L\ge4$ divisible by the orders of their three pair-products in $K_0$. For each unordered pair $ij$ take a dihedral group of order $2L$: the two named colors are generating reflections whose product has order $L$, and the third color is the identity. In the product of $K_0$, the three dihedral groups, and a parity factor of order two, take the subgroup generated by the three diagonal tuples of colors, each with odd parity. Its Cayley graph $Q$ is finite, simple, connected, cubic, bipartite and of girth at least $g$.

The subgroup generated by $A,B$ maps isomorphically to the $AB$ dihedral factor: its product has order exactly $L$ in the full product and two alternating-letter involutions generate at most $2L$ elements. The $AC$ subgroup has image in $\{1,A\}$ in that factor. Thus $\langle A,B\rangle\cap\langle A,C\rangle=\{1,A\}$; the same holds after permuting colors. The alternating cycles on any color pair are left cosets of its two-color subgroup. For any two distinct edges of the same color there is therefore a second color that places them on different alternating cycles.

Choose two colors uniformly, and on each of their cycles choose one of its alternating perfect matchings independently and fairly. This rational matching law has edge marginals $1/3$. For different-colored edges, the two color pair choices that contain only one of their colors already give disagreement probability $1/3$. For different edges of the same color the separated-cycle choice gives disagreement at least $1/6$. Agreement is always at least $1-1/3-1/3=1/3$. Delete a vertex $v$ to make three ports. Condition the matching law on its selected edge $J=j$ at $v$ and write $t_j$ for the conditional inclusion probability of a fixed internal edge. Since $\Pr(J=j)=1/3$, $\sum_jt_j=1$. Comparison with that particular port edge gives $2(1-t_j)/3\ge1/6$, hence $t_j\le3/4$. In particular,
\[
 \sum_j t_j(1-t_j)\ge3/8,\qquad
 \sum_j\min(t_j,1-t_j)\ge1/2 .
\]
Indeed the maximum of $\sum t_j^2$ on this simplex is $(3/4)^2+(1/4)^2$ and the second sum is either one or twice $1-\max_j t_j$.

Take the cubic macrograph from Theorem~\ref{three}, or more generally any simple triangle-free cubic macrograph with an order-$r$ moment of gap $\eta>0$. Substitute one copy of $Q-v$ at each macrovertex, linking the ports along the old edges as in Theorem~\ref{highgirth}. The shore count gives the old projection partition in any model of the enlarged graph; the proof of that theorem gives connectivity, girth, a strictly positive ordinary state and all asserted local order properties. The number of vertices increases by a factor depending only on $g$.

To lift the old moment choose at each gadget, independently for each $j$, a random matching $M_j$ with the law just constructed conditional on $J=j$. For fixed tables and old incident symbols $p_j$, substitute $\sum_j1_{e\in M_j}p_j$ for an internal symbol and retain the old macroedge symbol at an external edge. Complements go to complementary expressions. Each new star is a disjoint partition by subsets of one old star: for fixed $j$ exactly the port incident to $j$ needs its external edge. Products, idempotence and sum identities reduce to the old star relations without degree increase. Thus every admissible relation multiple vanishes after substitution and evaluation. Positivity on every square of degree at most $r$ follows from the linear substitution. Average over the finitely many rational tables. Rationality and, when present, commutativity are preserved.

Each $L(p_j)\ge\eta$ from comparison with zero. Distinct edge bits handled in the same gadget, including its ports, give a gap of at least $3\eta/6=\eta/2$ in either orientation: after substitution the disagreement is the sum over $j$ of $L(p_j)$ times the conditional disagreement in that matching. Distinct retained external labels keep their original gaps. For an internal bit against an independently sampled label $Z$ (including a retained bit or a bound), write $P$ for its substituted bit and $\bar P$ for its table mean. Without any commutativity across stars,
\[
 {\mathbb E}[(P-Z)^2]=(\bar P-Z)^2+\sum_j t_j(1-t_j)p_j
\]
modulo old star relations; this follows by keeping the order of the mixed products and using $P^2=P$. The same variance holds for a complementary orientation. Positivity therefore gives at least $3\eta/8$. With a commutative input moment, the coefficients $L(p_jp'_k)$ for any two old stars form a genuine two-star coupling: each is the expectation of an idempotent square of degree two, and the row and column sums are the one-star weights. Given $j,k$ and the independent other table, either outcome comparison has probability at least $\min(t_j,1-t_j)$ on the first table. The gap is thus at least $\sum_j L(p_j)\min(t_j,1-t_j)\ge\eta/2$. Retained bits and constants correspond to deterministic choices on the other side. This does not presume a probability distribution on all old stars. Using the commutative $\eta=5/36$ yields $5/72$; the variance argument alone would give $5/96$. Distinct parameters may use incompatible sources and models. No optimality for the constants is asserted.
\end{proof}

\section{An exact boundary relation for two terminals}\label{twoterm}
Consider an edge-projection presentation: incident edge projections are orthogonal and every vertex star sums to the identity~\cite[Lemma~6.1 in the preprint version]{qmatch}. Our target here is a model on a \emph{nonzero} real or complex Hilbert space. Individual edge projections are allowed to vanish. Let $U$ be an induced bipartite interior with shores $A,B$ in a finite simple graph. Every edge leaving $U$ ends at one of two distinct outside terminals $w_1,w_2$. The piece includes the internal edges and the terminal--interior edges, but not a possible terminal--terminal edge. Fix a Hilbert space and all exterior projections satisfying their star constraints away from the terminals and orthogonality there. Write $Q_i$ for the complement of the exterior star sum at $w_i$. Let $\mathcal F$ consist of the sets $S\subseteq\{1,2\}$ such that a matching of the piece covers all of $U$ and exactly the terminals indexed by $S$. These are ordinary matching patterns in the sense of~\cite[Sec.~2]{ev}.
\begin{thm}\label{term}
The given exterior assignment extends on the \emph{same} Hilbert space if and only if $Q_1,Q_2$ commute and the activity set $S$ of every nonzero joint eigenspace of $(Q_1,Q_2)$ belongs to $\mathcal F$. The activity set records which eigenvalues are one. If one specified piece edge must have nonzero projection, require in addition that one nonzero joint activity sector have a matching of its pattern using that edge.
\end{thm}
\begin{proof}
Let $P_i^+$ and $P_i^-$ be sums of the new projections at $w_i$ on edges entering $A$ and $B$, respectively. They are orthogonal and total $Q_i$. Subtracting the sum of all the $B$-stars from that of all the $A$-stars cancels every internal edge and yields
\[
 X_1+X_2=(|A|-|B|)I,\qquad X_i=P_i^+-P_i^-,\qquad Q_i=X_i^2.
\]
Thus the $X_i$ commute and have spectrum in $\{-1,0,1\}$. Each nonzero activity sector contains a nonzero joint sign sector. In any unit vector in that sign sector take expectations of the piece edges. They sum to one at the interior vertices and active terminals; all expectations on inactive boundary edges or on edges into the wrong shore at an active terminal vanish. Remove these edges and the inactive terminals, putting each remaining terminal on the shore opposite its permitted neighbors. The weights now form a fractional perfect matching of a bipartite graph. Its shores have equal size and Hall's inequalities follow by summing the weights on a subset of one shore and bounding by its neighbors on the other. An ordinary perfect matching follows. No individual edge is asserted to leave a sign sector invariant.

Conversely choose on each nonzero joint activity sector a matching of its allowed pattern. Assign to each piece edge the sum of the sector projections whose chosen matchings use it. Interior stars partition the identity and the new terminal edges partition $Q_i$. They are therefore orthogonal to the original external star at that terminal. All external projections remain unchanged. For the marked-edge refinement, a nonzero positive projection has nonzero compression to at least one sign sector: otherwise its positive square root vanishes on every summand of the identity. A vector there gives a fractional matching with positive weight on this edge. By bipartite matching decomposition at least one ordinary matching in a convex decomposition uses that edge (subtract a minimum positive weight times a perfect support matching and repeat). The converse is obtained by choosing that matching on the designated nonzero activity sector. This does not assert that the original edge projection, its rank, or the support of several marked edges can be preserved on the same space.
\end{proof}
\begin{cor}
For the unmarked exterior extension problem every such piece can be replaced by a graph with the same terminals and at most two interior vertices, uniformly for all exterior assignments and all Hilbert dimensions.
\end{cor}
\begin{proof}
Parity of $|U|+|S|$ forces $\mathcal F$ to be empty or a subfamily of either $\{\varnothing,\{1,2\}\}$ or $\{\{1\},\{2\}\}$. For the impossible family use an isolated interior vertex. For the six nonempty families the requisite pieces and boundary conditions are:
\begin{center}
\begin{tabular}{lll}
allowed patterns&replacement&boundary condition\\ \hline
neither only&no interior&$Q_1=Q_2=0$\\
both only&one fresh leaf at each terminal&$Q_1=Q_2=I$\\
both or neither&length-three terminal path&$Q_1=Q_2$\\
only $i$ (two cases)&one fresh leaf at $w_i$&$Q_i=I,\ Q_{3-i}=0$\\
either singleton&length-two terminal path&$Q_1+Q_2=I$
\end{tabular}
\end{center}
Each stated equation follows directly from the new stars and conversely suffices. The classical list is not new; the point is the equivalence with arbitrary exterior projections. The one-terminal case is included by leaving the second terminal unattached to the piece (so its deficit must vanish). Equivalently the signed shore difference at one terminal is the scalar $(|A|-|B|)I$: balance forbids all boundary projections, imbalance $\pm1$ consumes the terminal on the corresponding side, and larger imbalance is impossible. Theorem~\ref{term} supplies the precise interior matching test as well. A faithful model of all named events need not survive any of these replacements.
\end{proof}

\part{Faithful gluing and prescribed interfaces}
We now change from graph star presentations to covers of an existing OMP. The Boolean results depend on intrinsic source order and a shared faithful seam. The operator-algebra results instead fix local models and preserve the entire marked operator relations. The general tree theorem and single-cycle theorem address forced order in these prescribed models.
\section{The cover and its interfaces}\label{cover}
A nonzero projection model of a hypergraph need not distinguish its vertices \cite[Remarks 5.6 and 5.11]{HW}; these requirements should not be identified \cite{Fritz}.
   
Let $P$ be a nontrivial OMP, the union of finitely many sub-OMPs $P_i$. Make the following assumptions:
\begin{enumerate}[label=(\roman*),leftmargin=*,nosep]
\item Every orthogonal sum defined in $P$ is computed in a single $P_i$ containing its operands. The constants and complements agree on overlaps.
\item In $P_i$ a finite Boolean subalgebra $B_i$ is generated by variables indexed by a finite context $C_i$ in a common variable set $X=\bigcup_i C_i$. Repeated variables denote the same element of $P$; a negative literal denotes its actual complement. For $i\ne j$, $P_i\cap P_j\subseteq B_i\cap B_j$.
\item The truth tuples of the atoms of $B_i$ on $C_i$ form $S_i\subseteq\{0,1\}^{C_i}$. On these very coordinates $S_i$ is defined by clauses of at most two literals; this is called \emph{bijunctive}. No auxiliary coordinates with hidden gluing requirements are presumed.
\end{enumerate}
Set $\Om=\{w\in\{0,1\}^X:w|_{C_i}\in S_i\text{ for all }i\}$. For $e\in B_i$ let $[e]_i$ be the set of $w\in\Om$ whose local atom lies below $e$. Assume also
\[
 e\in B_i\cap B_j\quad\Longrightarrow\quad [e]_i=[e]_j.\tag{C}
\]
This is well-definedness on repeated labels, not separation of unequal labels. It holds if overlaps consist only of named shared literals, their complements and constants. Under (C) we write $[e]$. The \emph{set} $B=\bigcup_iB_i$ need not be a single Boolean subalgebra. The hypotheses concern an existing OMP: they do not say that a presentation by arbitrary pasted sets is one.

For an intrinsic sufficient specification, name every nonconstant label shared by distinct pieces (one from each complementary pair suffices). Require the shared labels in each piece to lie in a finite Boolean algebra, take the subalgebra they generate as $B_i$, and require its actual atom tuples on those names to be bijunctive. Then (C) is automatic; (i) is still required. Conversely the relation requiring exactly one of three named outcomes is not bijunctive: the coordinatewise majority of $100,010,001$ is $000$, whereas every two-literal clause is preserved by majority.
\section{Two events and the order of the source}
Each clause $\neg u\vee v$ yields edges $u\to v$ and $\neg v\to\neg u$ on literals, with repetition for a unit clause. The classical/operator equivalence for mere satisfiability of bijunctive constraints is already due to Atserias, Kolaitis and Severini \cite[Lemma 7 and Theorem 3]{AKS}. Mere satisfiability is not label separation.

\begin{lem}\label{path}
If no strongly connected component contains complementary literals, a partial list $\Gamma$ of required literals extends to a simultaneous solution unless there exist $u,v\in\Gamma$, possibly equal, with $u\to\cdots\to\neg v$.
\end{lem}
\begin{proof}
Every path has a reversed complemented path. If the forward closure of $\Gamma$ contains opposite literals, paths from $u,v\in\Gamma$ concatenate, after contraposition of one, into the forbidden path. Otherwise declare the closure true and its complements false. The remaining strongly connected components form an acyclic graph, in distinct complementary pairs. Select a sink in the remainder, declare it true and its opposite false, and repeat. No edge leads from a true component to a false one: previously true components form a forward-closed set and previously false ones its backward-closed opposite; a selected sink has no unassigned successor. This gives the extension. Conversely a forbidden path rules one out.
\end{proof}

\begin{thm}[Intrinsic boundary order]\label{order}
Under the cover hypotheses, $\Om$ is nonempty and, for $e,f\in B$,
\[
 [e]\subseteq[f]\quad\Longleftrightarrow\quad e\le_P f.
\]
In particular, $\Om$ separates all distinct boundary labels.
\end{thm}
\begin{proof}
An implication gives $u\le_P v$ because the incompatible truth pair is absent in its actual Boolean context. Thus all paths give source inequalities. A literal mutually reachable with its opposite would equal its complement, impossible in a nontrivial OMP. Lemma~\ref{path} with no literals prescribed gives $\Om\ne\varnothing$.

Take an atom $a$ of $B_i$ and an atom $b$ of $B_j$. If no $w$ extends both tuples, Lemma~\ref{path} gives a path $u\to\cdots\to\neg v$ for their required literals. Both required literals cannot belong solely to the same tuple: its nonzero atom would be below both $v$ and $v'$. Otherwise $a\le u\le v'\le b'$ or the reversed inequality with $a,b$ exchanged, so $a\perp b$. The atoms need not be atoms of $P$.

If $[e]\subseteq[f]$, every context atom below $e$ and every context atom below $f'$ fail this simultaneous extension. For fixed $b\le f'$ their orthogonality gives $a\le b'$ for each $a\le e$. Joining these finitely many orthogonal atoms in $P$ gives $e\le b'$. Now join the atoms below $f'$ to obtain $f'\le e'$. Thus $e\le f$. Empty joins represent zero. Conversely if $e\le_P f$, write $f=e\oplus(f\ominus e)$. By (i) some piece $P_l$ contains $e,f$. A boundary element occurring in $P_l$ belongs to $B_l$, either by its own occurrence or by (ii) on the intersection with another piece. Its Boolean order gives truth-set inclusion, with (C) allowing the original representatives.
\end{proof}

There is a two-factor operator version even for a constraint presentation considered \emph{without} a given OMP. Assign projections $P_x$ on a nonzero space, commuting within each context, and require forbidden atom projections to vanish. For two allowed context atoms $a,b$, some such model has $P_bP_a\ne0$ if and only if their tuples extend to one $w\in\Om$. Indeed the same implication paths give inclusions of ranges; base inconsistency would make a projection equal to its complement, and an incompatible tuple pair forces orthogonality. A scalar assignment proves the converse. A nonzero product need not give a common eigenvector. Nor does this test extend to longer products: in unconstrained singleton contexts on $\mathbb R^2$, take $P$ onto $e_1$ and $Q$ onto $e_1+e_2$. Then $(I-P)QP\ne0$ although no truth assignment makes $P,Q,\neg P$ all true.

\section{Faithful gluing}\label{faithsec}
\begin{thm}\label{glue}
For a cover satisfying \textup{(i)--(iii)} and \textup{(C)}, $P$ admits a weak Hilbert embedding if and only if every $P_i$ does.
\end{thm}
\begin{proof}
Necessity is restriction. In the converse direction work first over $\mathbb C$. Choose faithful local models on spaces $H_i$ and an infinite cardinal $\kappa\ge\dim H_i$ for all $i$. Represent each $w\in\Om$ by a summand of dimension $\kappa$. On their orthogonal sum $H$ assign to each boundary event $e$ the projection onto the sum over $[e]$. These assignments are well-defined and separate the events by Theorem~\ref{order}. Each nonzero local atom has dimension $\kappa$ in this representation. Amplify each local model to multiplicity $\kappa$; by faithfulness its nonzero $B_i$ atoms also all have dimension $\kappa$. Unitarily identifying the corresponding atom ranges transports each local model to $H$, agreeing with the prescribed projections on the entire $B_i$. The resulting maps combine by (i),(ii) to a morphism, without yet guaranteeing injectivity.

For each unequal pair it suffices to find such an aligned morphism distinguishing that pair. Within one piece this follows from local faithfulness; for two boundary labels use Theorem~\ref{order}. Otherwise let $p\in P_i\setminus B_i$ be exterior and $q$ a label in another piece. The owner of $p$ is unique. Conjugate only piece $i$ by a unitary commuting with all $B_i$ atom projections. This fixes the boundary and leaves $q$ unchanged. If every such conjugacy fixed the projection of $p$, its off-diagonal blocks would vanish by independent sign changes on the atom sectors. Its diagonal blocks would commute with all unitaries on the corresponding sector, hence be scalar projections. It would equal a union of $B_i$ atoms, contradicting local faithfulness. Its orbit therefore contains more than one point and can avoid the projection of $q$. The direct sum, over all unequal pairs, of one distinguishing global morphism per pair gives a single injective one. Complexifying a faithful real model is faithful, as is viewing a complex space as real; hence existence is the same over both fields. No common finite dimension is asserted.
\end{proof}

\begin{cor}[Local order reflection]\label{ref}
If the local embeddings also reflect order, one may choose a global weak embedding reflecting order.
\end{cor}
\begin{proof}
In an aligned model, for $p\in P_i$ let $U_i(p)$ be the join of the $B_i$ atom sectors in which $\ran P_p$ has nonzero component, viewed as a boundary label; put $L_i(p)=U_i(p')'$. Local order reflection gives $L_i(p)\le p\le U_i(p)$. The closed span of the orbit of $\ran P_p$ under block unitaries is the range of $U_i(p)$: signs isolate each component and rotations span its sector. By orthocomplementation, the intersection of the orbit is the range of $L_i(p)$.

A same-piece nonorder is already separated. For two labels $p,q$ belonging to no common piece, choose their respective pieces $i,j$ and independently vary their aligning unitaries. If either label is a boundary label its range is simply fixed. If all conjugacies gave $P_p\le P_q$, taking the span of the left orbit and intersection of the right would give $[U_i(p)]\subseteq[L_j(q)]$. By Theorem~\ref{order} and transitivity, $p\le_P q$. Each nonorder is therefore witnessed by some conjugated model. Their direct sum reflects order and is injective. This does not assert preservation of nonorthogonal joins and meets.
\end{proof}

\begin{cor}[Classical pieces]
If each piece has a separating family of two-valued OMP states, then so does $P$. In particular, if all pieces are Boolean algebras, $P$ weakly embeds into a Boolean algebra.
\end{cor}
\begin{proof}
Each nonzero $B_i$ atom occurs in a local state because the family separates it from zero. For each $w$, independently choose one local state over its selected atom in every piece. These choices agree on overlaps and yield a global two-valued state by (i). Every prescribed local state occurs in such a tuple: its atom has nonempty truth set by Theorem~\ref{order}. Thus same-piece pairs are separated, and boundary pairs are separated by $\Om$. For an exterior $p\in P_i\setminus B_i$, some atom allows two different local values of $p$. Otherwise the union of precisely the atoms forcing value one would agree with $p$ on all local states, contrary to their separating property. Choose an extending $w$ over this atom and vary the choice in piece $i$ only; this separates $p$ from any fixed label in another piece. Evaluation in the product of these two-element Boolean algebras is the desired embedding.
\end{proof}

\section{Solving only the Boolean seam}\label{lin}
We now remove the assumption that every orthogonal sum occurs in a single piece. Keep a finite cover by genuine sub-OMPs, with every overlap contained in its two finite Boolean interfaces. Arbitrary finite Boolean interfaces are allowed. A \emph{faithful seam chart} is one injection from their union to projections that is a unital Boolean morphism on each interface; its images need not commute across interfaces.

Let $U$ be the real vector space with a symbol $[p]$ for each label in $P$, modulo $[0]=0$, $[p]+[p']=[1]$, and $[a]+[b]=[c]$ for each orthogonal sum $a\oplus b=c$ witnessed in one piece. Say that the cover has property (Lin) if the last relation holds in $U$ for \emph{all} actual global orthogonal sums. This asks for linear dependence of relations on labels, not for a projection model.
\begin{thm}\label{linear}
Under (Lin), $P$ weakly embeds in a Hilbert lattice if and only if each piece weakly embeds and the seam has a faithful chart. For bijunctive named interfaces satisfying (C), the seam-chart requirement can be omitted.
\end{thm}
\begin{proof}
Restriction proves necessity. Amplify the seam chart and all faithful piece representations to the same infinite multiplicity, at least their original dimensions. Each local Boolean atom then has the same nonzero dimension in its two representations. Align these atom spaces as in Theorem~\ref{glue}. The aligned local maps agree on overlaps and induce one real-linear map $U\to B(H)_{\rm sa}$. If $p\oplus q=r$ globally, their images satisfy $P+Q=R$ by (Lin). In particular $0\le P\le R$, whence $RP=P$ and $QP=0$. Thus all global sums are preserved. Same-piece pairs and seam pairs are separated. For each remaining unequal pair, vary the private piece of one event by an atom-preserving conjugacy as in Theorem~\ref{glue}; the linear argument still proves preservation of all sums. Direct-sum these pairwise separating morphisms.

For named bijunctive interfaces, the forward implication $[e]\subseteq[f]\Rightarrow e\le f$ in Theorem~\ref{order} uses only implication paths and actual source inequalities, not co-locality. It therefore still proves separation of unequal seam labels. Their truth sets give the faithful diagonal chart. We make no corresponding converse order assertion without further hypotheses.
\end{proof}
\paragraph{Strictness.} In the Boolean algebra on four singleton points take the five subalgebras $B_{ij}$ with atoms $i,j,\{i,j\}'$, for all pairs except $34$. They cover all labels. The sum $\{1,2\}\oplus\{3\}=\{1,2,3\}$ is not local: only the omitted $B_{34}$ could contain all three labels. Nevertheless $\{1,3\}$ and $\{2,4\}$ are complements and their local expansions give the unit as the sum of the four singletons in $U$. All labels now expand into their singleton sums, so (Lin) holds. For genuine private events paste a fresh copy of $\mathrm{MO}_2$ horizontally to each bag and paste all five copies horizontally to the ambient Boolean algebra, identifying only bounds. Distinct summands have no nontrivial cross-sums. The original $B_{ij}$ form a faithful coordinate seam chart. Each augmented bag embeds weakly: represent its three atoms by orthogonal real two-planes in dimension six, and its fresh $\mathrm{MO}_2$ by two complementary pairs of distinct three-planes, giving four distinct projections different from all Boolean labels. This example is for arbitrary finite Boolean seams, not a bijunctive example.

\section{A finite matrix interface for two prescribed models}\label{matrix}
The Boolean interface in Theorem~\ref{glue} is a condition on the source. Here we instead prescribe two concrete weak embeddings and ask to preserve their operator relations. The boundary projections may fail to commute. The point is to identify which \emph{source labels} can be separated; we make no novelty claim for amalgamation of operator algebras itself (compare \cite{adel}).

Let a finite OMP $P=P_1\cup P_2$ be covered by two sub-OMPs with common part $B=P_1\cap P_2$. Every orthogonal sum of $P$, including its operands and its value, is to occur in one piece. Bounds and complements agree. Fix weak embeddings $E_i:P_i\to\mathrm{Proj}(H_i)$ on nonzero complex Hilbert spaces. Write $A_i=C^*(E_i(P_i))$ and $D_i=C^*(E_i(B))$ for the concrete unital operator algebras. Only $D_i$ must be finite dimensional.

\begin{thm}[Gluing with all prescribed local operator relations]\label{matrixglue}
There are unital faithful $*$-representations $\pi_i$ of $A_i$ on a common Hilbert space for which $x\mapsto\pi_i(E_i(x))$ agrees on the overlap and weakly embeds $P$ if and only if:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The boundary prescription $E_1(b)\mapsto E_2(b)$ for $b\in B$ extends to a $*$-isomorphism $f:D_1\to D_2$.
\item For $x\in P_1$ and $y\in P_2$, if $E_1(x)\in D_1$ and $E_2(y)=f(E_1(x))$, then $x=y$ in $P$.
\end{enumerate}
In the affirmative case each $\pi_i$ may be taken unitarily equivalent to an ampliation (a direct sum of copies) of the given representation. The intersection of the two images $\pi_i(A_i)$ can be made exactly the common boundary algebra.
\end{thm}
\begin{proof}
If such representations exist, their restrictions to $D_i$ identify the algebras generated by exactly the same boundary projections. Inverting either faithful restriction gives (a). An equality as in (b) survives both representations; injectivity of the glued label map proves (b).

Conversely identify $D_1,D_2$ by $f$, writing $D=\bigoplus_j M_{n_j}(\mathbb C)$. Matrix units identify each $H_i$ as $\bigoplus_j\mathbb C^{n_j}\otimes K_{ij}$, with $D$ acting on the first factors. Each multiplicity space $K_{ij}$ is nonzero by faithfulness. Take an infinite cardinal $\kappa\ge\max(\dim H_1,\dim H_2)$ and replace each model by $\kappa$ copies. Each resulting multiplicity now equals $\kappa$. Thus we may transport both faithful copies to a common $H$ with $D$ represented identically. Denote the transported images of $A_i$ by $A_i$ again.

On the direct sum of one copy of $H$ for each unitary $u$ of the commutant $D'$, represent the two sides by
\[
 T\longmapsto \bigoplus_u T,\qquad S\longmapsto\bigoplus_u u S u^* .
\]
These are faithful, agree on $D$ and each is a direct sum of unitary conjugates of the amplified original model. If their outputs coincide, the summand $u=I$ gives $T=S$. Commuting with every unitary of $D'$ then places $T$ in $D''=D$: unitaries linearly span a complex unital operator algebra closed under continuous functional calculus, and the represented finite-dimensional algebra $D$ is weakly closed. This proves exact intersection. Condition (b) now separates cross-piece labels, and the original weak embeddings separate labels in the same piece. The cover ensures that each required orthogonal sum is preserved.
\end{proof}

\begin{cor}[Finite ampliations of the given models]\label{matrixmult}
Suppose $H_1,H_2$ are finite dimensional and \textup{(a),(b)} hold. A faithful glued label model on a finite common carrier using only positive integer copies of each given local model exists if and only if the ordered multiplicity vectors $(\dim K_{1j})_j$ and $(\dim K_{2j})_j$ are proportional. The least complex dimension under this restriction is then $\mathrm{lcm}(\dim H_1,\dim H_2)$.
\end{cor}
\begin{proof}
Necessity follows by restricting the copies to $D$. Conversely choose the smallest positive copy counts giving equal total dimensions: proportionality then makes all corresponding multiplicities equal. Align $D$ by a unitary. The unitary group of $D'$ is a product of finite-dimensional unitary groups, hence a connected real analytic manifold. For each $x\in P_1$, $y\in P_2$, $x\ne y$, the function
\[
 u\longmapsto \|E_1(x)-uE_2(y)u^*\|_{\rm HS}^{\,2}
\]
with $E_i$ denoting the aligned copies is real analytic and not identically zero, by (b) and the commutant argument in the theorem. Its zero set is closed with empty interior. Finitely many such zero sets cannot cover the group. One unitary separates every pair on this carrier. We do not assert exact operator-algebra intersection at the finite minimum.
\end{proof}

\paragraph{An unnamed boundary value.}
Take the horizontal sum of four four-element Boolean algebras (only their bounds are identified). Use the first two blocks on both sides, with the third only on side one and the fourth only on side two. Represent the two shared binary questions on $\mathbb C^2$ by $p=\mathrm{proj}(1,0)$ and $q=\mathrm{proj}(1,1)$, where $\mathrm{proj}(v)$ projects onto the span of $v$. These generate $M_2(\mathbb C)$, as $pq(I-p)$ is a nonzero off-diagonal matrix unit up to scale. Send the distinct new questions on the two sides to the same $r=\mathrm{proj}(1,2)$. Both local models are injective. But
\[
                  5r=2I-3p+4q
\]
makes the unwanted identification unavoidable under faithful representations of these fixed models. This obstruction is not a failure of weak embeddability of the source: changing the fourth question to $\mathrm{proj}(1,3)$ gives a weak embedding, even over the real plane.

The results preserve required orthogonality but do not forbid additional cross-piece orthogonality or reflect order. Realifying a complex weak model gives a real weak embedding, not a real minimum-dimension assertion. Whether arbitrary sources admit suitable covers or local models remains outside the theorem.

\section{Forced orders along a finite tree of operator algebras}\label{tree-path}
In the preceding two-piece theorem we asked only for label separation, assuming finite-dimensional common boundary algebras. We now ask for order reflection in fixed vertex models with arbitrary complex boundary $C^*$-algebras. The one-edge interpolation criterion and its alignment and orbit arguments were obtained in the separately prepared bidual-boundary supplement \cite[Theorem~1]{bidual-order}; the finite-tree theorem extends that argument to the original edge biduals along a path. The path criterion from \cite{tree} makes the intermediate projection mediators explicit in the original vertex and edge biduals without taking the bidual of an iterated amalgamated product. Existence of the underlying tree amalgam is not the assertion at issue here; full fundamental $C^*$-algebras of graphs are established constructions \cite{fg}.

Let $T$ be a finite nonempty tree. Each vertex $v$ carries a nonzero unital complex $C^*$-algebra $A_v$. Each edge $e=vw$ carries a unital $C^*$-algebra $D_e$ and specified unital injective $*$-homomorphisms $\iota_{e,v}:D_e\to A_v$, $\iota_{e,w}:D_e\to A_w$. A joint model consists of faithful unital $*$-representations $\pi_v:A_v\to B(H)$ on one Hilbert space agreeing on both copies of each $D_e$. We do not require them to be ampliations of initially specified concrete representations.

Fix the path $v_0,\ldots,v_k$ between two vertices, with $e_j=v_{j-1}v_j$. Write
\[
\alpha_j=\iota_{e_j,v_{j-1}}^{**},\qquad
\beta_j=\iota_{e_j,v_j}^{**}.
\]
Here $A^{**}$ is the enveloping von Neumann algebra of $A$. The indicated maps are injective (Hahn--Banach extension of functionals) and normal, so preserve arbitrary meets of projections. For $P\in\operatorname{Proj}(A_{v_0})$ define the successive envelopes
\begin{equation}\label{tree-env}
 R_0=P,\qquad d_j=\bigwedge\{d\in\operatorname{Proj}(D_{e_j}^{**}):R_{j-1}\le \alpha_j(d)\},
 \qquad R_j=\beta_j(d_j).
\end{equation}
The set contains $1$, and meet preservation makes $d_j$ its least element.

\begin{thm}[Exact tree path criterion]\label{tree-main}
For $Q\in\operatorname{Proj}(A_{v_k})$, the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\pi_{v_0}(P)\le \pi_{v_k}(Q)$ in every joint model of the entire tree.
\item $R_k\le Q$ in $A_{v_k}^{**}$.
\item There exist $c_j\in\operatorname{Proj}(D_{e_j}^{**})$ such that
\[
 P\le\alpha_1(c_1),\qquad
 \beta_j(c_j)\le\alpha_{j+1}(c_{j+1})\quad(1\le j<k),\qquad
 \beta_k(c_k)\le Q.
\]
For $k=0$ the last condition means $P\le Q$ in the single vertex.
\end{enumerate}
\end{thm}
Taking $c_j=d_j$ gives (ii)$\Rightarrow$(iii), and (iii)$\Rightarrow$(ii) follows inductively by minimality in \eqref{tree-env}. In a joint model the restrictions that agree on $D_e$ have equal normal extensions on $D_e^{**}$, although these extensions need not be faithful. Applying the extended representations to the chain shows (iii)$\Rightarrow$(i). The remaining direction follows by calculating all the directions a path can reach while maintaining agreement on every edge.

\subsection{Alignment and independent path variations}
\begin{lem}\label{tree-align}
There exists a joint model $(\sigma_v)$ in which each normal extension
$\overline\sigma_v:A_v^{**}\to\sigma_v(A_v)''$ is faithful. The common edge representation identifies $D_e^{**}$ faithfully and normally with its bicommutant.
\end{lem}
\begin{proof}
Choose one infinite cardinal $\kappa$ bounding the sizes of all state spaces and dimensions of all universal representations of the vertex and edge algebras. At each vertex take $\kappa$ copies of its universal representation. Its restriction to an incident $D_e$ contains the cyclic representation of each state of $D_e$ on a reducing subspace: extend the state to $A_v$ and take the closed cyclic $D_e$-subspace of its GNS summand. Using disjoint amplified copies gives a reducing embedding of $\kappa$ copies of the universal edge representation into this restriction. Conversely the restriction has Hilbert dimension at most $\kappa$, and is an orthogonal sum of at most $\kappa$ cyclic representations; it embeds reductively into the amplified universal edge representation.

Mutual reducing isometries give unitary equivalence. Indeed, given such intertwiners $V:H_1\to H_2$ and $W:H_2\to H_1$, put $L=H_1\ominus WH_2$ and $H_0=\bigoplus_{n\ge0}(WV)^nL$. These summands are orthogonal and reducing. Use $V$ on $H_0$ and $W^*$ on $H_0^\perp$. The two images fill $H_2$ orthogonally since $WVH_0=H_0\ominus L$ and $W$ identifies $H_2$ with $H_1\ominus L$. Thus the two amplified restrictions at each edge are unitarily equivalent. Root the tree at any vertex, and carry each child representation to the common Hilbert space by an intertwining unitary for its edge to its parent. No second predecessor imposes another choice. Universal vertex ampliations and the identified universal edge ampliations have faithful normal extensions as claimed.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{tree-main}, (i)$\Rightarrow$(ii)]
Take the model of Lemma~\ref{tree-align}, root $T$ at $v_0$, and write $M_j$ for the represented edge bicommutant on $e_j$. Choose $u_j\in\mathcal U(M_j')$ independently, and use the identity on every off-path edge. Let $g_w$ be the product of chosen unitaries along the path from $v_0$ to $w$, with those nearer the root on the left and $g_{v_0}=1$. Replace $\sigma_w$ by $a\mapsto g_w\sigma_w(a)g_w^*$. If $w$ is a child of $z$, then $g_w=g_zu_{zw}$, and $u_{zw}$ commutes with the original common boundary image. Thus all edges, including in the off-path branches, retain their boundary identifications, and every vertex remains faithful.

Write $\widehat P=\sigma_{v_0}(P)$ and $\widehat Q=\sigma_{v_k}(Q)$. In these joint models the order in (i) says
\[
 u_k^*\cdots u_1^*\ran\widehat P\subseteq\ran\widehat Q
 \quad\text{for all independent choices of }u_1,\ldots,u_k.
\]
Let $K_j$ be the closed span of all subspaces reached by the first $j$ choices, starting at $K_0=\ran\widehat P$. Linearity and continuity give
\[
 K_j=\overline{\operatorname{span}}\{u^*\xi:u\in\mathcal U(M_j'),\ \xi\in K_{j-1}\}.
\]
This space reduces every unitary of $M_j'$, since the group contains inverses. Its orthogonal projection belongs to $(\mathcal U(M_j'))'=M_j$; it is the least $M_j$-projection containing $K_{j-1}$ since every such projection commutes with all the unitaries. By induction that projection equals $\overline\sigma_{v_j}(R_j)$: both edge embeddings have the same represented bicommutant and Lemma~\ref{tree-align} reflects projection order on their vertices. Therefore (i) implies $K_k\subseteq\ran\widehat Q$, and faithfulness gives $R_k\le Q$. Equivalently, if $R_k\not\le Q$, at least one genuine tuple of unitary choices witnesses failure of the endpoint order on the whole tree, since otherwise the closed span would still be contained in $\ran\widehat Q$.
\end{proof}

\subsection{Preserving all source nonorders}
Let an OMP $P_*$ be covered by induced sub-OMPs at the vertices. Fix at every vertex an order-reflecting weak embedding $x\mapsto E_v(x)$ into a complex Hilbert projection lattice, with these labels in $A_v$. Assume each source label occurs on a connected subtree; on each of its edges its two projection labels are images of the same element of $D_e$. Assume bounds and complements agree on overlaps and every required orthogonal sum, its value and both operands occur in a single piece. We insist on agreement on the whole prescribed boundary algebra, not just some of its named projections. When edges are specified only by generators, the two markings must first induce $*$-isomorphic generated edge algebras.
\begin{cor}\label{tree-omp}
There is a joint model inducing an order-reflecting weak embedding of $P_*$ if and only if, for every ordered cross nonorder $x\not\le_{P_*} y$, the path between their vertex choices admits no chain in Theorem~\ref{tree-main}(iii) from $E_v(x)$ to $E_w(y)$.
\end{cor}
\begin{proof}
Connected occurrences and edge agreement give one projection per source label. A chain forces a prohibited order by Theorem~\ref{tree-main}. Conversely, for each such ordered pair take one witnessing representation of the entire tree from the theorem and take their direct sum; use the base model if there are no cross nonorders. A directed order fails in the sum as soon as it fails in one summand. Nonorders within a single vertex persist by faithfulness, since $P\le Q$ iff $(1-Q)P=0$. Every required complement and orthogonal sum is preserved in its piece. Source order is preserved because $x\le y$ implies $y=x\oplus z$ for some $z$. Order reflection now implies injectivity. The result is independent of which occurrence of a label is used.
\end{proof}
Even a finite number of nonorders bounds only the number of summands, not their Hilbert dimensions. Realification of a constructed complex projection model preserves the stated orders, complements and orthogonal sums; no classification for prescribed real $*$-algebras or assertion about arbitrary meets and joins follows. This criterion concerns fixed local operator models. It does not settle whether a suitable choice of local models exists for a given OMP. On a cycle, independent path variations no longer suffice, because two paths must preserve the same literal edge identifications.

\subsection{One edge: why bidual projections cannot be replaced by original edge projections}\label{tree-bidual-example}
The following finite labeled example is from \cite{bidual-order}. It concerns failure of order reflection for specified models, not failure of intrinsic weak embeddability. Take the horizontal sum of five four-element Boolean algebras, with only the bounds identified. The first three binary questions form the common sub-OMP; one further question belongs privately to each piece.

Set $D=C([0,1],M_2(\mathbb C))$. Represent the three common questions by $p=\operatorname{diag}(1,0)$, the constant rank-one projection $q$ with every entry $1/2$, and the continuous rank-one projection field
\[
 c(t)=\begin{pmatrix} f(t)&\sqrt{f(t)(1-f(t))}\\
 \sqrt{f(t)(1-f(t))}&1-f(t)\end{pmatrix},
 \qquad f(t)=(1+t)/4.
\]
The constant projections $p,q$ generate the constant matrix units, since $pq(1-p)=e_{12}/2$. Compressing $c$ by $p$ gives $f e_{11}$, and constant matrix units give $fI$. This selfadjoint coordinate separates $[0,1]$, hence the three projections generate $D$. The three questions and their complements are distinct rank-one projection fields (already at $t=0$), so form a faithful order-reflecting local boundary chart.

For $i=0,1$, put $A_i=D\oplus M_2(\mathbb C)$ and mark the boundary by the unital injection $\iota_i(d)=(d,d(i))$. On side $0$ take the private question to have image $P_0=(0,I)$; on side $1$ let its private question have image $Q_1=(1_D,0)$. Use faithful unital concrete representations of these $A_i$. The private question or its complement is incomparable with either sign of every proper boundary question: its first component is zero or the identity and its second is the opposite, while every boundary ray at $i$ is rank one. Thus the local charts reflect order. The marked boundary and private central projection generate each $A_i$, since multiplication by the central projection recovers both summands and evaluation onto $M_2(\mathbb C)$ is surjective.

In $D^{**}$ set $e=1_{\{0\}}(g)$ for the central function $g(t)=tI$, using Borel spectral calculus. Normality of the extended evaluations gives $\operatorname{ev}_0^{**}(e)=I$ and $\operatorname{ev}_1^{**}(e)=0$. The images $\iota_i^{**}(e)=(e,\operatorname{ev}_i^{**}(e))$ therefore satisfy
\[
 P_0\le \iota_0^{**}(e),\qquad \iota_1^{**}(e)\le Q_1.
\]
Theorem~\ref{tree-main} for one edge forces $P_0\le Q_1$ in every faithful literal simultaneous realization. There can be no interpolating \emph{projection} $h\in D$: its endpoint values would have to satisfy $h(0)=I$ and $h(1)=0$, whereas continuous projections on a connected interval have constant rank. A positive contraction such as $(1-t)I$ is not a projection; no failure of positive-contraction interpolation is asserted. The two private questions are incomparable in the source.

Nevertheless a faithful weak gluing of these very prescribed models exists. On $L^2([0,1],\mathbb C^2)\oplus\mathbb C^2\oplus\mathbb C^2$, where $M_d$ denotes multiplication by a field $d$, take
\[
 \pi_0(d,m)=M_d\oplus m\oplus d(1),
 \qquad
 \pi_1(d,m)=M_d\oplus d(0)\oplus m.
\]
They agree on $D$, and are faithful because Lebesgue measure has full support and the matrix summands appear separately. The private outputs are $(0,I,0)$ and $(I,I,0)$, not equal or complementary; their complements are likewise distinct. Old boundary labels remain separable on the multiplication summand, and no proper boundary label equals a private sign since the former is a rank-one field whereas the latter is zero or the identity on that summand. All prescribed sums occur locally. Thus weak gluing survives but order reflection fails for these fixed local algebras; this does not obstruct an OMP embedding with freely chosen models.

\section{Literal boundary agreement around a single cycle}\label{cy-cycle-section}
On a tree there is only one path between two vertices. On a cycle, the two paths between the same vertices must result in the \emph{same} identification of the endpoint spaces. Here we compute its set of possible values, using only the original local algebras. A fundamental $C^*$-algebra of a graph can allow an implementing unitary on a closing edge \cite{fg}; we require the given boundary inclusions to agree pointwise in one Hilbert space, with no residual conjugation. In contrast to Section~\ref{matrix}, the edge algebras need not be finite dimensional and the compatibility requirement extends around an entire cycle.

Let $G$ be a finite simple cycle. Each vertex $v$ carries a nonzero unital complex $C^*$-algebra $A_v$, and each edge $e=vw$ carries a unital $C^*$-algebra $D_e$ with specified unital injective $*$-homomorphisms $j_{ev}:D_e\to A_v$, $j_{ew}:D_e\to A_w$. A \emph{joint model} consists of faithful unital $*$-representations $\pi_v:A_v\to\mathcal{B}(H)$ satisfying $\pi_vj_{ev}=\pi_wj_{ew}$. Thus all local operator relations are preserved, but the representations need not be ampliations of initially given concrete ones.

Fix $\theta=\max(\aleph_0,\max_v |A_v|)$ and $\kappa=2^\theta$. On each $A_v$ take the $\kappa$-fold ampliation $\sigma_v:A_v\to\mathcal{B}(H_v)$ of its universal representation. Write $\widehat P=\sigma_v(P)$ for a projection at $v$. For an oriented edge $v\to w$ define the transport set
\[
 \mathcal{I}(v,w)=\{t:H_v\to H_w\ \text{unitary}:
         t\sigma_v(j_{ev}d)=\sigma_w(j_{ew}d)t\quad(d\in D_e)\}.
\]
If $t_0\in\mathcal{I}(v,w)$, this set is $t_0\mathcal{U}((\sigma_vj_{ev})(D_e)')$, with the prime denoting the commutant of the represented boundary algebra. Such a $t_0$ always exists by Lemma~\ref{cy-sat}. For a directed arc $\gamma=(v_0,\ldots,v_k)$ put
\[
 \mathcal{I}(\gamma)=\mathcal{I}(v_{k-1},v_k)\cdots\mathcal{I}(v_0,v_1).
\]
This is an ordinary set product. For distinct vertices $v,w$, orient both arcs $\gamma_1,\gamma_2$ from $v$ to $w$ and set
\[
 \mathcal S(v,w)=\mathcal{I}(\gamma_1)\cap\mathcal{I}(\gamma_2).
\]
Neither product is closed up in any topology before taking the intersection.

\begin{thm}\label{cy-main}
A joint model exists if and only if $\mathcal S(v,w)$ is nonempty for one pair of distinct vertices (equivalently, for every such pair). If models exist, the order from $P\in\operatorname{Proj}(A_v)$ to $Q\in\operatorname{Proj}(A_w)$ holds in all joint models if and only if
\[
       S\widehat P S^*\le\widehat Q \quad\text{for all } S\in\mathcal S(v,w).
\]
Each transport in this intersection is realized by a joint model of the entire cycle.
\end{thm}

\subsection{Saturation and exact closure}
\begin{lem}\label{cy-sat}
Every joint model can be replaced, without changing any order or nonorder between its labeled projections, by one whose vertex representations are individually unitarily equivalent to $\sigma_v$. The restrictions of $\sigma_v,\sigma_w$ at each edge are unitarily equivalent even when no joint model exists.
\end{lem}
\begin{proof}
For a joint model $(\pi_v)$ take $B=C^*(\bigcup_v\pi_v(A_v))$. A norm-dense rational complex $*$-subalgebra has size at most $\theta$, so the state space of $B$ has size at most $2^\theta$ and each GNS space has Hilbert dimension at most $\theta$. The $\kappa$-amplified universal representation $\lambda$ of $B$ has dimension $\kappa$ and is faithful. Passing to $\lambda\pi_v$ preserves the edge equalities and all projection orders and nonorders, since $P_0\le Q_0$ iff $(1-Q_0)P_0=0$.

Each state of $A_v$ extends across its faithful inclusion to a state of $B$. The closed cyclic $A_v$-subspace of the GNS vector for that extension is reducing and realizes the original state representation. By allocating separate copies for each state and each repetition (at most $\kappa$ allocations), $\lambda\pi_v$ contains a reducing copy of $\sigma_v$. Conversely, $\lambda\pi_v$ decomposes as at most $\kappa$ cyclic representations, and embeds reductively into $\sigma_v$. Mutual reducing isometries give unitary equivalence: for isometries $V:H_1\to H_2$, $W:H_2\to H_1$ intertwining in opposite directions, put $L=H_1\ominus WH_2$. Use $V$ on the reducing orthogonal sum $\bigoplus_{n\ge0}(WV)^n L$ and $W^*$ on its orthogonal complement. These restrictions have orthogonal images spanning $H_2$, as $WV$ shifts the sum onto its complement of $L$ within that sum. This proves the first assertion. The identical restriction argument for a single inclusion $D_e\hookrightarrow A_v$ identifies the restriction of $\sigma_v$ with the $\kappa$-amplified universal representation of $D_e$, independently of whether the whole cycle is feasible.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{cy-main}]
After Lemma~\ref{cy-sat}, a joint model has representations $a\mapsto h_v\sigma_v(a)h_v^*$ for unitaries $h_v:H_v\to H$. Along an oriented edge $v\to w$, the intertwiner $h_w^*h_v$ belongs to $\mathcal{I}(v,w)$. Along either arc these factors telescope to the very same $S=h_w^*h_v$. The comparison of endpoint projections in this model is $S\widehat P S^*\le\widehat Q$.

Conversely, choose $S$ in the intersection and one exact factorization of it along each arc. Set $H=H_v$ and $h_v=1$. For an arc edge from $a$ to $b$ with chosen factor $t$, set $h_b=h_at^*$. Both recursions yield $h_w=S^*$ at their terminal vertex; they share no other interior vertices or edges. They therefore assign a unitary at every vertex, compatible on every edge. Conjugating each $\sigma_a$ by $h_a$ gives a faithful joint model with the asserted endpoint transport. This proves both the feasibility criterion and the universal order test.
\end{proof}
\begin{cor}\label{cy-omp}
Suppose an orthomodular poset (OMP) is covered by induced vertex sub-OMPs equipped with fixed, order-reflecting weak Hilbert embeddings into projections of $A_v$. Assume the occurrences of every label form a connected subgraph and agree on its edges through the prescribed boundary markings. Bounds and complements agree on overlaps; each required orthogonal sum, its operands and its value occur in a single piece. There is an order-reflecting weak joint embedding preserving the full specified algebras if and only if the cycle is feasible and, for every ordered cross nonorder $x\not\le y$, there is a transport in $\mathcal S(v,w)$ violating the corresponding projection order.
\end{cor}
\begin{proof}
Edge agreement and connected occurrence give a well-defined global label. Necessity is Theorem~\ref{cy-main}. For sufficiency, direct-sum one whole-cycle model witnessing each required cross nonorder; use a base model when this list is empty. Within a vertex all nonorders persist by faithfulness. Complements and orthogonal sums persist in their pieces, so every source order persists since $x\le y$ implies $y=x\oplus z$ for some $z$. All source nonorders persist, so order is reflected and the label map is injective. Even if the direct sum has finitely many summands, they need not be finite dimensional.
\end{proof}

\subsection{A feasible square in which each arc test misses an order}
Consider opposite vertex algebras $A,B$ and two relay vertices $D_1,D_2$. Use $D_i$ as the algebra on each edge incident to the $i$th relay, with identity inclusion there and markings $\alpha_i:D_i\hookrightarrow A$, $\beta_i:D_i\hookrightarrow B$ at the endpoints. Any joint model identifies the generated subalgebras
\[
 D_A=C^*(\alpha_1(D_1),\alpha_2(D_2)),\quad
 D_B=C^*(\beta_1(D_1),\beta_2(D_2))
\]
by a faithful $*$-isomorphism extending both markings. Conversely, if the markings extend to such an isomorphism, align the amplified endpoint representations on the identified algebra by Lemma~\ref{cy-sat}'s single-inclusion argument; restrict there to obtain both relay representations. The square is then feasible.

In particular set $A=B=M_2(\mathbb C)$. Use the two maximal abelian subalgebras generated respectively by the rank-one projections $p,q$ onto $(1,0),(1,1)$, with identical markings at both endpoints. Together they generate $M_2$, since $pq(1-p)=e_{12}/2$. Mark a third projection $t$ onto $(1,i)$ at each endpoint. Its range lies in neither of the two atom lines of either abelian boundary. In either boundary the least dominating projection for $t$ is thus $1$, which is not below $t$ at the other endpoint. Equivalently, along each arc by itself a diagonal unitary in that boundary's eigenbasis can move the line $t$. Along the whole cycle every model identifies the two copies of $t$, since both markings agree on the jointly generated $M_2$. The identical $M_2$ representation witnesses feasibility.

For a source OMP take the horizontal sum of four binary questions $p,q,x,y$, sharing only $0,1$ between their four-element Boolean blocks. The opposite pieces contain $(p,q,x)$ and $(p,q,y)$, with $x$ and $y$ both represented by $t$ in their respective pieces. The two relay pieces contain the questions $p$ and $q$, respectively. Distinct proper local labels are distinct lines, so each vertex model reflects order; every occurrence subgraph is connected and the orthogonal sums are local. The source pair $x\not\le y$ can survive on either arc separately, but no faithful joint model of the square preserves it. This is an obstruction for these \emph{fixed} operator models, not for the OMP with freely chosen models. Realification of a complex solution preserves the stated orders and weak sums, but gives no classification for prescribed real algebras. General Harding--Wang Problem~8 remains open here.

\section{Conclusions and boundaries of the partial solution}
Theorem~\ref{fixed} has a fixed source and an all-orders hypothesis. Theorems~\ref{ob} and~\ref{simult} quantify instead over families of finite sources, showing why bounded moment and bounded local tests do not combine into a general criterion. Theorem~\ref{states} lifts prescribed positive operator data on its restricted graph families; it does not lift projections or guarantee injectivity. Theorems concerning graph partitions (including the two-terminal replacement) have the particular source and boundary hypotheses stated above.
Theorem~\ref{glue} gives faithful local-to-global embeddings under the stated Boolean interface conditions. Theorem~\ref{matrixglue} fixes two prescribed concrete models and their finite boundary algebras. The tree path theorem identifies the projection order forced by literal equality of whole boundary algebras, using their enveloping bidual projections as mediators, and the cycle theorem uses intersection of two exact transport sets (not intersections of two independently obtained order tests).
A positive weak-Hilbert conclusion implies the corresponding positive instance of Problem~9 because a Hilbert projection lattice is an OML; a negative Hilbert conclusion need not exclude every OML target. Strong lattice gluing over a fixed represented pentagon, strict projection-range constraints and the index obstruction for supplied strong charts \cite{pentagon,ranges,indexchart} are different problems. No general classification of arbitrary OMPs, least embedding dimension, or solution of general Harding--Wang Problem~8 follows.

\end{document}